\documentclass[11pt]{article}
\usepackage[backend=biber,bibencoding=utf8,texencoding=ascii,style=alphabetic,sorting=nyt,maxbibnames=99,
  maxalphanames=4,minalphanames=3,doi=false,url=false,eprint=false,isbn=false]{biblatex}
\DeclareLabelalphaTemplate{%
  \labelelement{%
    \field[final]{shorthand}
    \field[strwidth=3,strside=left,ifnames=1]{labelname}
    \field[strwidth=1,strside=left]{labelname}}
  \labelelement{\field{year}}}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,top=1.02in,bottom=1.07in,left=1.16in,right=1.16in,
            headheight=15pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype,enumitem,array,booktabs,graphicx,placeins}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\definecolor{ink}{HTML}{143553}
\definecolor{accent}{HTML}{086C68}
\definecolor{rust}{HTML}{9B462B}
\usepackage[unicode,bookmarksnumbered=true,bookmarksdepth=3,colorlinks=true,linkcolor=ink,
            citecolor=accent,urlcolor=accent,pdfdisplaydoctitle=true]{hyperref}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}

\usepackage{fancyhdr}
\newcommand{\shorttitle}{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{stepclaim}{Claim}[section]

\crefname{stepclaim}{Claim}{Claims}
\Crefname{stepclaim}{Claim}{Claims}

\theoremstyle{definition}

\theoremstyle{remark}

\crefname{observation}{Observation}{Observations}
\crefname{claim}{Claim}{Claims}
\crefname{example}{Example}{Examples}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\newcommand{\titlekeywords}[2]{%
  \par\medskip\noindent\textbf{Keywords:} #1\par
  \noindent\textbf{MSC 2020:} #2\par}

\newcommand{\statementspace}[1][2.7]{%
  \par
  \ifdim\pagegoal<\maxdimen
    \ifdim\pagetotal<\pagegoal
      \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip
        \newpage
      \fi
    \fi
  \fi}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\eps}{\varepsilon}

\setlist[enumerate]{leftmargin=*}
\setlist[itemize]{leftmargin=*}
\setlist{topsep=4pt,partopsep=0pt,itemsep=3pt,parsep=1pt}
\allowdisplaybreaks[1]
\date{}
\author{}

\makeatletter
\renewcommand{\@maketitle}{%
  \newpage\null\vskip .7em%
  \begin{center}%
    {\LARGE\color{ink}\@title\par}%
    \ifx\@author\@empty\else
      \vskip 1em{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}%
    \fi
    \ifx\@date\@empty\else\vskip .75em{\large\@date\par}\fi
  \end{center}\par\vskip .55em}
\newcommand{\articlecontents}{%
  \begingroup
    \setcounter{tocdepth}{1}%
    \small
    \renewcommand*\l@section[2]{%
      \@dottedtocline{1}{0em}{2em}{##1}{##2}}%
    \tableofcontents
  \endgroup}
\makeatother

\usepackage{flafter}
\renewcommand{\shorttitle}{Submodular minimization under congruence constraints}
\hypersetup{pdftitle={Submodular Minimization under Congruence Constraints for Every Fixed Modulus}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pin}[2]{\cL[#1,#2]}
\DeclareMathOperator{\stab}{Stab}
\newcommand{\En}{\operatorname{Enum}}
\title{Submodular Minimization under\\Congruence Constraints for Every Fixed Modulus}
\author{%
\begin{tabular}[t]{c}Jonathan Bodine\\ \normalsize\texttt{jonathan.m.bodine@berkeley.edu}\end{tabular}
  \qquad
  \begin{tabular}[t]{c}Phillip Kerger\\ \normalsize\texttt{kerger@berkeley.edu}\end{tabular}
  \\[0.8em]
  \normalsize Department of Industrial Engineering and Operations Research\\
  \normalsize University of California, Berkeley}
\hypersetup{pdfauthor={Jonathan Bodine, Phillip Kerger}}
\begin{document}
\maketitle
\vspace{-.75em}
\begin{abstract}
Submodular function minimization is solvable in strongly polynomial time, but imposing an additional cardinality constraint already makes the problem NP-hard. A natural question is whether the problem remains polynomial-time solvable when the cardinality of the minimizing set is prescribed modulo a fixed integer \(m\). Nägele, Sudakov, and Zenklusen gave a strongly polynomial algorithm for this problem when \(m\) is a prime power and left open the case of moduli with several distinct prime factors.

In this paper, we resolve this question by giving a deterministic strongly polynomial algorithm for submodular minimization under a cardinality congruence for every fixed modulus. More generally, our algorithm handles any fixed number of simultaneous linear congruences with arbitrary integer coefficients and arbitrary fixed moduli. The submodular function is given by a value oracle on an explicitly represented ring family, that is, a family of sets closed under union and intersection.

We establish a stronger result that allows the congruence constraints to be specified after the submodular minimization problems have been solved. Given a submodular function on a ground set of \(n\) elements and a fixed finite abelian group \(G\) of order \(m\), we construct a list of \(n^{O(m)}\) sets with the following property: For every assignment of group elements to the ground set and every attainable prescribed sum, the list contains a minimum-value set whose elements have that sum.

As applications, we obtain deterministic strongly polynomial algorithms for minimum cuts and maximum-weight closures in directed graphs subject to congruence constraints on the total weight of the vertices on the selected side of the cut or in the closure.
\titlekeywords{submodular minimization, congruence constraints,
finite abelian groups, strongly polynomial algorithms, transversals,
ring families}{90C27 (primary); 68Q25, 05D15, 11B75 (secondary)}
\end{abstract}

\section{Introduction}\label{sec:intro}

Submodular minimization covers classical problems such as minimum cuts and maximum-weight closures in digraphs. Given two vertices
$s$ and $t$ of a capacitated digraph, we can ask for a minimum
$s$--$t$ cut among those with an odd number of vertices on the
side containing $s$. More generally, one can prescribe the size of that side modulo an
integer $q$.

Let $V$ be a finite set and let $\cL\subseteq 2^V$ be a
\emph{ring family}, that is, a family closed under union and
intersection. Given a value oracle for a submodular function $f\colon\cL\to\Q$, a positive integer $q$,
and a residue $r$, we consider the problem
\begin{align}
                              \min\{f(X):X\in\cL,\ |X|\equiv r\pmod q\}. \label{problem: main-problem}
\end{align} 
In the cut problem, $\cL$ consists of the sets containing $s$
and avoiding $t$, and $f(X)$ is the capacity of the cut leaving
$X$. We consider fixed moduli, since for $q>|V|$ a congruence fixes $|X|$ exactly. With $s$ and $t$ added as isolated vertices, fixing $|X|$ so that half of the other vertices lie on each side expresses the NP-hard minimum bisection problem.

For parity constraints, Padberg and Rao~\cite{PadbergRao} gave a polynomial-time algorithm for minimum odd cuts in undirected graphs. Gr\"otschel, Lov\'asz, and Schrijver~\cite{GLS81,GLS84} showed more generally how to minimize a submodular function over sets of prescribed parity.
Goemans and Ramakrishnan~\cite[Theorem~2, Corollary~3, and Lemma~4]{GR} give a polynomial-time
algorithm for forbidding a single residue of $|X|$ for any modulus $q$. The cardinality case of their Lemma~4 already appears in~\cite[Corollary~10.4.7]{GLS}.
For $q>2$, however, prescribing a residue amounts to forbidding the other $q-1$
residues at once, which their result does not cover. N\"agele, Sudakov, and
Zenklusen~\cite[Theorems~1.1 and~1.2]{NSZ} gave a strongly polynomial
algorithm for integer-valued $f$ and every fixed prime power $q$, and left open whether the problem remains polynomial-time solvable
when $q$ has several distinct prime divisors \cite[Section~7]{NSZ}.
As a route to conditional hardness for these moduli,
Brakensiek, Gopi, and Guruswami conjectured that certain set
families defined by square-free monomials are strict sublevel sets
$\{X:f(X)<0\}$ of submodular functions $f$ \cite[Section~3.5 and Conjecture~3.33]{BGG}.
In \Cref{sec:lifts}, we show that this conjecture \textit{fails}.
More recently, N\"agele, N\"obel, Santiago, and Zenklusen~\cite[Theorem~10]{NNSZ}
solve a feasibility version, finding a member of a ring family whose element labels sum to a prescribed value in a
fixed finite abelian group, or reporting that none exists.

\subsection{Our contributions}

We show that the problem (\ref{problem: main-problem}) is polynomial-time solvable for every fixed modulus.
Our algorithm also handles any fixed number of linear congruences
with arbitrary integer coefficients and possibly different fixed
moduli. Let $G$ be a finite abelian group of order $m$, written
additively. Given labels $\lambda_v\in G$ for $v\in V$ and a
target $r\in G$, we consider
\begin{equation}\label{eq:sfm}
       \min\{f(X):X\in\cL,\ \lambda(X)=r\},
       \qquad \lambda(X)=\sum_{v\in X}\lambda_v .
\end{equation}
For $k$ congruences $\sum_{v\in X}\xi_{iv}\equiv r_i\pmod{q_i}$
take $G=\bigoplus_{i=1}^k\Z/q_i\Z$ and $r=(r_1,\ldots,r_k)$, with the $i$th coordinate of
$\lambda_v$ equal to $\xi_{iv}$ modulo $q_i$ (\cref{cor:weighted}).

We specify $\cL$ by sets of required and excluded elements and
a digraph $(V,E)$ in which an arc $uv$ means that selecting $u$
requires selecting $v$. The members are the sets that contain the
required elements, avoid the excluded ones, and are closed under the
arcs. Every ring family on a nonempty ground set has such a description (\cref{sec:implementation}).

\begin{theorem}[Congruence-constrained minimization]\label{thm:main}
Let $G$ be a fixed finite abelian group of order $m$, $V$ a finite set,
$\cL\subseteq 2^V$ a ring family given by sets of required and
excluded elements and a digraph $(V,E)$ of implications, and
$f\colon\cL\to\Q$ a submodular function given by a value oracle.
For labels $\lambda\in G^V$ write $\lambda(X)=\sum_{v\in X}\lambda_v$.
There is a deterministic strongly polynomial algorithm that, given
$\lambda$, computes simultaneously for all $r\in G$
\[
       \operatorname{opt}(r)=\min\{f(X):X\in\cL,\ \lambda(X)=r\}
       \qquad(\min\emptyset=+\infty)
\]
and a minimizing set for every $r$ with $\operatorname{opt}(r)<+\infty$. The algorithm has cost
$(2+|V|+|E|)^{O(m)}$ in the oracle model of \cref{sec:implementation}, and
all its oracle queries are to members of $\cL$.
\end{theorem}

\paragraph{Depth of the enumeration.}
We use the enumeration of N\"agele, Sudakov, and Zenklusen
\cite[Section~1.2]{NSZ}. Choose at most $h$ elements to include and
at most $h$ to exclude. Among sets satisfying these requirements,
we minimize $f$ without the congruence, using a strongly
polynomial algorithm for submodular minimization such as
Schrijver's~\cite{Schrijver} or that of Iwata, Fleischer, and Fujishige~\cite{IFF}.
If any such sets exist, we retain the least minimizer under inclusion.
Trying all $(|V|+1)^{O(h)}$ choices gives a list of candidates, and
for each target label we output the cheapest candidate of that
label. We call $h$ the \emph{depth} of the enumeration.

For one cardinality congruence modulo a prime power $q$, depth $q-1$ suffices
\cite[Theorems~1.4 and~1.5]{NSZ}. We prove that for any finite abelian
group of order $m$, depth $h(m)=12(m-1)$ produces a list containing every inclusion-minimal optimum of problem \eqref{eq:sfm} for every target label. We call an optimum \emph{inclusion-minimal} if no proper subset of it is optimal for the same target.

To see that the list contains a given inclusion-minimal optimum
$S$ of label $r$, consider the family $\cL^-=\{Y\subseteq S:S\setminus Y\in\cL\}$ of
deletions from $S$, a ring family containing $\emptyset$. Define the
decrease of $f$ under a deletion $Y$ by
\[
                    F_S(Y)=f(S)-f(S\setminus Y),
\]
so $F_S(\emptyset)=0$.
The function $F_S$ is supermodular, as $f$ is submodular. A deletion $Y$ with $\lambda(Y)=0$ leaves $S\setminus Y$ with label $r$, so $F_S(Y)\le0$ since $S$ is optimal. This is the hypothesis of
\cref{thm:positive} below, with ground set $S$, family $\cL^-$,
$F=F_S$, and $g$ the restriction of $\lambda$ to $S$.

For a supermodular function $F$, call a member $X$ with $F(X)>0$ \emph{positive}. Requiring the minimized sets to contain a set
$P\subseteq S$ that meets every positive deletion forbids all of
them, since a deletion cannot remove an element of $P$. Such a set $P$ is a
\emph{transversal} (hitting set) of the positive sets, and our main structural result bounds its size.

\statementspace[7]
\begin{samepage}
\begin{theorem}[Positive-set transversal]\label{thm:positive}
Let $G$ be a finite abelian group of order $m$, and let $\cL\subseteq 2^V$ be a ring family on a finite set $V$ with $\emptyset\in\cL$. Let $F\colon\cL\to\R$ be supermodular with $F(\emptyset)=0$, and let $g\in G^V$.
If $F(X)\le0$ for every $X\in\cL$ with $g(X)=\sum_{v\in X}g_v=0$,
then there exists $P\subseteq V$ with $|P|\le12(m-1)$ such that
\[
                          X\cap P\ne\emptyset
                          \qquad\text{for every } X\in\cL\text{ with }F(X)>0.
\]
\end{theorem}
\end{samepage}

For the family $\cL^+=\{Y\subseteq V\setminus S:S\cup Y\in\cL\}$
of additions, the decrease
$F^+(Y)=f(S)-f(S\cup Y)$ is again supermodular and at most zero when $\lambda(Y)=0$. The theorem then gives a set of at most $h(m)$ elements outside $S$ to exclude. Including $P$ and excluding these elements makes $S$ a minimizer of $f$ among the sets satisfying both requirements. By submodularity, any such $X$ with $f(X)<f(S)$ would make $S\setminus X$ a positive deletion missing $P$ or
$X\setminus S$ a positive addition missing the excluded elements.
\Cref{lem:isolation} shows that the requirements can be chosen so that $S$ is the least minimizer.

For cyclic groups $G=\Z/m\Z$ both bounds, the transversal size and the depth, are optimal up to a constant factor. 
Let $\cL=2^V$ for a set $V$ of $m-1$ elements labeled one
modulo $m$, and take $F(X)=|X|$. Only the empty set has label
zero, and every singleton must be met, so $P=V$. For the depth, take $f(X)=-|X|$ and target zero. The only optimum is then
the empty set. With any elements excluded and none included, the only minimizer of $f$ is
the set of elements not excluded. So the empty set is found only if
all $m-1$ elements are excluded, matching the lower bound in~\cite[Section~6]{NSZ}.

\paragraph{Comparison with the prime-power case.}
Call the inclusion-minimal sets with $F>0$ the \emph{minimal positive sets}.
Every nonempty union of minimal positive sets is positive (\cref{clm:trim}). For labels all equal to one modulo $q$, no such union has size
divisible by $q$, by the hypothesis of \cref{thm:positive}. The complements of these nonempty unions form an intersection-closed family with no member of size congruent to $|V|$ modulo $q$. For prime powers $q$, N\"agele, Sudakov, and Zenklusen \cite[Definition~1.3 and
Theorem~1.5]{NSZ} show that for every such family some set of at most $q-1$ elements is contained in no member. That set meets every nonempty union, in particular every minimal positive set, so it is a transversal. For $q$ with
several distinct prime factors, Brakensiek, Gopi, and Guruswami
\cite[Corollary~3.19]{BGG} give, for every $h$, such an intersection-closed family in
which every set of at most $h$ elements lies in some member. Their construction uses low-degree polynomials of Barrington, Beigel, and Rudich~\cite{BBR} that vanish modulo $q$ on the Boolean cube only at the all-zero vector. So for these moduli
intersection closure and the avoided residue alone give no bound, and the
proof of \cref{thm:positive} must use that the sets come from a
supermodular function.

\paragraph{Applications and extensions.}
Returning to the cut problem, we can prescribe the total label
of the selected side and include a weight for each vertex.

\begin{corollary}[Congruence-constrained cuts and closures]\label{cor:cuts}
Fix a finite abelian group $G$. Given a digraph with nonnegative
rational arc capacities, rational vertex weights, vertex labels
$\lambda_v\in G$, and a target $r\in G$, one can minimize over vertex sets $X$ the
capacity leaving $X$ minus the total weight of $X$ subject to
$\lambda(X)=r$ in deterministic strongly polynomial time.
One can also require or exclude individual vertices,
impose implications on membership in $X$, and require $X$ to be
nonempty and proper. The only optimization subroutine needed
is a directed minimum cut without the congruence.
\end{corollary}

With zero capacities we obtain maximum-weight closures with
prescribed labels. In the problem of N\"agele and Zenklusen~\cite{NZ}, a congruence is imposed on the sum of nonnegative integer
vertex labels on one side of an undirected global cut.
For each fixed modulus, \cref{cor:cuts} solves it exactly for rational capacities, with each edge replaced by two
opposite arcs of equal capacity.

When $\cL$ is given by implications alone and $f(\emptyset)=0$, \cref{prop:heights} extends \cref{thm:main} to integer potentials. It minimizes the Lov\'asz extension of $f$ over integer vectors $\varphi$ with $\varphi_o=0$ at a fixed vertex $o$, $\varphi_u\le\varphi_v$ for each implication $uv$, and $\sum_v\varphi_v\lambda_v=r$. 

\paragraph{Combining solutions to subproblems.}
In \eqref{eq:sfm}, choosing $X$ determines the total label.
In our companion paper on integer programming, we encounter a
variant in which fixing $X$ leaves several subproblems to solve.
Each contributes a label of its own, and these labels must sum to
$r-\lambda(X)$. We therefore need to know, for each subproblem,
which labels are attainable and how much it costs to attain each one.

We record this information in a \emph{table} for each subproblem.
We include the minimum cost of the subproblem at $X$ in $f(X)$
and record as a \emph{penalty} the extra cost of attaining a given
label. Thus at each $X\in\cL$ a table offers a finite list of
options, each consisting of a label in $G$ and a nonnegative penalty.
There is always a default option of penalty zero. We choose $X$ and
one option from each table to minimize $f(X)$ plus the total penalty
subject to the label constraint.

The options a table offers may depend, for example, on which of
a few specified elements belong to $X$. More generally, fix an
integer $d\ge1$. We allow each table to depend on $X$ through its
intersections with at most $d$ chains. Here a chain is an ordered
list of distinct elements whose intersection with every member
of $\cL$ is an initial segment of the list. A single element is a chain.

Each table must satisfy the following condition. For any $X,Y\in\cL$ and an option offered at each, the table offers one option at $X\cap Y$ and one at $X\cup Y$ with the same sum of labels. The new
penalties sum to at most the given ones plus
$f(X)+f(Y)-f(X\cap Y)-f(X\cup Y)$ (condition \eqref{eq:uncross} in
\cref{sec:tables}). Under this condition, depth $O(dm^2)$ suffices,
however many tables there are (\cref{thm:localopt}). Here the enumeration
minimizes $f$ alone, and each candidate is charged the least total
penalty of options that give it the target label.

\Cref{tab:prior} compares our results with earlier work.

\begin{table}[!t]
\caption{Comparison with previous results. Depth $h$ means at most
$h$ elements included and at most $h$ excluded; $m$ is the group
order, and $d$ bounds the number of chains each table of options
depends on
(\cref{sec:tables}).}\label{tab:prior}
\medskip
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.29\textwidth}>{\raggedright\arraybackslash}p{.33\textwidth}>{\raggedright\arraybackslash}p{.30\textwidth}@{}}
\toprule
Problem & Previous result & This paper\\
\midrule
One cardinality congruence modulo $q$
 & \cite[Theorems~1.4 and~1.5]{NSZ}: prime power $q$, depth $q-1$
 & every fixed modulus $q$: depth $12(q-1)$ (\cref{thm:positive,lem:isolation})\\
Congruences on $|X\cap V_i|$ for $V_i\subseteq V$, $i=1,\ldots,k$
 & \cite[Theorems~4.2 and~4.3]{NSZ}: common prime-power modulus $q$, depth $k(q-1)$
  & any fixed list of moduli $q_1,\ldots,q_k$ (\cref{cor:weighted}); depth exactly $\sum_i(q_i-1)$ when all $q_i$ are powers of one prime (\cref{prop:pgroups})\\
Congruences with integer coefficients
 & \cite[Theorem~16]{NSZtu}: one congruence with a fixed prime-power modulus and integer-valued $f$
 & any fixed number of congruences with integer coefficients, any fixed moduli (\cref{cor:weighted})\\
Forbidding one residue
 & \cite{GR}: any modulus
 & prescribing a residue, any fixed modulus (\cref{thm:main})\\
Sets of prescribed label in a fixed finite abelian group
 & \cite[Theorem~10]{NNSZ}: feasibility, find such a set
 & minimizing a submodular function over these sets (\cref{thm:main})\\
Vertex-label congruences on undirected global cuts
 & \cite[Theorems~1 and~2]{NZ}: randomized approximation scheme for fixed moduli, randomized exact for fixed products of two primes. \cite[Theorem~1.1]{NSZ} with integer capacities, as observed in~\cite[Section~1]{NZ}: deterministic exact for fixed prime-power moduli
  & deterministic exact, any fixed finite abelian group (\cref{cor:cuts})\\
Vertex-label congruences on $s$--$t$ cuts
 & \cite[Theorem~16]{NSZtu}, applied with integer capacities: deterministic exact for fixed prime-power moduli
  & deterministic exact, any fixed finite abelian group (\cref{cor:cuts})\\
Tables of labeled options depending on the selected set through at most $d$ chains
 & ---
 & depth $O(dm^2)$ under condition \eqref{eq:uncross} (\cref{thm:localopt})\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Overview of the proof}\label{sec:overview}

\Cref{sec:algorithm} derives \cref{thm:main} from \cref{thm:positive}
as above (\cref{lem:isolation,lem:least}).

\Cref{sec:transversal} proves \cref{thm:positive} by induction on the
group order $m$. Suppose, for a contradiction, that the positive sets
cannot all be met by $12(m-1)$ elements. After any set of elements is
excluded, the union of the remaining minimal positive sets has the largest value of $F$ among its subsets in $\cL$ (\cref{clm:trim}). \Cref{lem:scale} bounds this value from below, whatever set is excluded, by an amount that falls by a fixed $\delta>0$ for each excluded element. \Cref{lem:exchange} chooses a few elements and bounds the value from above when only these are excluded, contradicting the lower bound.

The upper bound uses the \emph{characters} of $G$, the homomorphisms
$\chi\colon G\to\Q/\Z$; a label is zero exactly when every character
vanishes on it. After a few exclusions, \cref{lem:regions} finds a member $U$ of $\cL$
inside the union and pairwise disjoint subsets of $U$, each cheap to
delete, two for each nonzero character, with labels on which that character is nonzero. If a nonzero character had fewer than two such subsets, excluding a few more elements would
reduce the problem to the kernel of that character, a smaller group.
The induction hypothesis, together with the excluded elements, would then
give a small transversal, contrary to the assumption (\cref{clm:profiles}).
\Cref{lem:exchange} chooses one element in each subset. For a member $X$
avoiding them, deleting suitable pieces of these subsets from $U$ leaves
a set whose union with $X$ is a member of label zero
(\cref{lem:onepin,lem:characters}), where the hypothesis gives $F\le0$.
Supermodularity turns this into the upper bound.

\Cref{tab:dependencies} shows where each principal result is proved and
what it uses.

\begin{table}[!htb]
\caption{Direct dependencies of the principal results and of three key
lemmas.}\label{tab:dependencies}
\medskip
\centering\small
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{.56\textwidth}@{}}
\toprule
Result & Proved in & Uses\\
\midrule
\cref{thm:main} & \cref{sec:algorithm} & \cref{lem:isolation}, \cref{lem:least}, \cref{thm:positive}, \cref{lem:implementation}\\
\cref{thm:positive} & \cref{sec:transversal} & \cref{lem:scale}, \cref{lem:regions}, \cref{lem:exchange}\\
\quad\cref{lem:regions} & \cref{sec:profiles} & \cref{thm:positive} for smaller groups\\
\quad\cref{lem:exchange} & \cref{sec:exchange} & \cref{clm:trim}, \cref{lem:regions}, \cref{lem:onepin}, \cref{lem:characters}\\
\cref{prop:pgroups} & \cref{sec:limitations} & \cref{clm:trim}, \cref{lem:polynomial}\\
\cref{cor:weighted} & \cref{sec:applications} & \cref{thm:main}\\
\cref{cor:cuts} & \cref{sec:cutproof} & \cref{lem:isolation}, \cref{lem:least}, \cref{thm:positive}, \cref{clm:cut}\\
\cref{prop:heights} & \cref{sec:heights} & \cref{thm:main}, \cref{lem:range}\\
\cref{thm:local} & \cref{sec:localproof} & \cref{clm:trim}, \cref{lem:scale}, \cref{thm:positive}, \cref{lem:patternloss}, \cref{lem:grow}\\
\cref{thm:localopt} & \cref{sec:localisolation} & \cref{lem:least}, \cref{lem:localisolation}\\
\quad\cref{lem:localisolation} & \cref{sec:localisolation} & \cref{lem:isolation}, \cref{thm:local}\\
\cref{cor:localp} & \cref{sec:localproof} & \cref{lem:isolation}, \cref{clm:trim}, \cref{prop:pgroups}, \cref{lem:polynomial}\\
\bottomrule
\end{tabular}
\end{table}

\Cref{sec:tables} and \cref{sec:localproof} treat tables
(\cref{thm:local,thm:localopt}) by a different induction.
\Cref{lem:localisolation} reduces \cref{thm:localopt} to \cref{thm:local}, a transversal bound with tables. \Cref{thm:local} assumes that wherever $F$ exceeds the total penalty of the chosen options, the total label lies outside a given set $Z$ of labels containing zero, extending the label condition of \cref{thm:positive}. The induction is on the number of labels outside $Z$. If no table offered two labels of small penalty, the default options would act like element labels on the sets the proof needs, and \cref{thm:positive} would apply, so the difficulty is a table that offers two such labels. The plan at the start of \cref{sec:localproof} shows how the proof handles it.

\subsection{Open questions}\label{sec:questions}

\paragraph{The exact bound for one modulus.}
How does the best bound in \cref{thm:positive} for $\Z/q\Z$
depend on the prime factorization of $q$? It lies between
$q-1$ and $12(q-1)$ and equals $q-1$ for prime powers.
\Cref{sec:depth} shows that $q-1$ does not always
suffice, even for labels all equal to one (\cref{prop:six}), and that depth five can fail for undirected $s$--$t$ cuts modulo six (\cref{prop:sixcut}).

\paragraph{The number of congruences.}
For $G=(\Z/q\Z)^k$, can one bound the transversal size by
$k$ times a constant depending only on $q$? This would make
the exponent in the running time linear in $k$. For prime
powers $q$ the exact bound is $k(q-1)$ (\cref{prop:pgroups}),
whereas our general bound $12(q^k-1)$ is exponential in $k$.

\FloatBarrier

\section{Minimization by enumeration (proof of Theorem~\ref*{thm:main})}\label{sec:algorithm}

This section reduces \cref{thm:main} to \cref{thm:positive}.
\Cref{sec:limitations,sec:applications,sec:tables} reuse
\cref{lem:isolation,lem:least}, and \cref{sec:localproof} reuses \cref{lem:isolation}.

For $P,Q\subseteq V$ we can require that a solution contain $P$
and avoid $Q$ by restricting the search to
\[
   \pin{P}{Q}=\{X\in\cL : P\subseteq X,\ X\cap Q=\emptyset\}.
\]
If this family is nonempty, the
minimizers of $f$ over it form a ring family by submodularity,
so their intersection is the unique least minimizer.

The proof follows the isolation argument of N\"agele, Sudakov, and Zenklusen~\cite[Lemmas~2.4 and~2.6]{NSZ}, building on Goemans and Ramakrishnan~\cite[Theorem~2]{GR}. Here we choose $P$ and $Q$ by applying \cref{thm:positive} separately to deletions and additions.

\begin{lemma}[Isolation by membership requirements]\label{lem:isolation}
Let $G$ be a finite abelian group of order $m$, $\cL\subseteq2^V$ a ring family on a finite set $V$, $f\colon\cL\to\R$ submodular, $\lambda\in G^V$, and $r\in G$. Let $S$ be an inclusion-minimal optimum of $f$ over the members of label $r$.
Let $h$ be such that the conclusion of \cref{thm:positive} holds
with $h$ in place of $12(m-1)$ for every instance over $G$.
There are $P\subseteq S$ and $Q\subseteq V\setminus S$ with
$|P|,|Q|\le h$ such that $S$ is the least minimizer of $f$ on
$\pin{P}{Q}$.
\end{lemma}
\begin{proof}
To make $S$ the least minimizer, we perturb the function for
deletions alone; ties with supersets are harmless. Use the ring families
\[
 \cL^-=\{Y\subseteq S:S\setminus Y\in\cL\},
 \qquad
 \cL^+=\{Y\subseteq V\setminus S:S\cup Y\in\cL\}.
\]
For $\eps>0$ chosen below, define on them the functions
\[
      F^-(Y)=F_S(Y)+\eps |Y|=f(S)-f(S\setminus Y)+\eps |Y|,
   \qquad
   F^+(Y)=f(S)-f(S\cup Y).
\]
Both functions vanish at the empty set and are supermodular: $Y\mapsto
S\setminus Y$ interchanges union and intersection, $Y\mapsto S\cup Y$
preserves them,
and the perturbation is modular. Every nonempty deletion of label zero
strictly increases $f$ by the choice of $S$. By finiteness we may
choose $\eps>0$ so small that all such deletions still
have $F^-(Y)<0$. Additions of label zero have $F^+(Y)\le0$ by
optimality.

Apply the bound $h$ to $F^-$ on $\cL^-$ with $\lambda$ restricted to $S$,
and to $F^+$ on $\cL^+$ with $\lambda$ restricted to
$V\setminus S$. This gives transversals $P\subseteq S$ and $Q\subseteq V\setminus S$. For $X\in\pin{P}{Q}$ the deletion $S\setminus X$
and the addition $X\setminus S$ are allowed, since $X\cap S$
and $X\cup S$ belong to $\cL$. They avoid their respective
transversals, so $F^-(S\setminus X)\le0$ and $F^+(X\setminus S)\le0$. Hence
\[
  f(X)+f(S)\ \ge\ f(X\cap S)+f(X\cup S)
     \ge\ 2f(S)+\eps |S\setminus X|,
\]
so $f(X)\ge f(S)+\eps|S\setminus X|$. Thus $S$ minimizes $f$ on
$\pin{P}{Q}$ and is contained in every minimizer.
\end{proof}

\subsection{Generating the list of candidates}\label{sec:oracle}

Write $\En(h)$ for the enumeration of depth $h$ described in
\cref{sec:intro}. It lists the least
minimizer of $f$ on each nonempty $\pin{P}{Q}$ for disjoint $P,Q$
of size at most $h$ each. Computing this list requires no knowledge
of the labels. Its only subroutine, the \emph{minimization oracle}, takes $P,Q$
and returns
a minimizer of $f$ on $\pin{P}{Q}$ together with its value,
or reports emptiness.

\statementspace[5]
\begin{lemma}[Enumeration of least minimizers]\label{lem:least}
For $n=|V|$ and any integer $h\ge0$, $\En(h)$ produces at most
$(n+1)^{2h}$ candidates using at most $(n+1)^{2h+1}$ calls to the
minimization oracle. Each call requires at most $h$ inclusions and $h+1$
exclusions.
\end{lemma}
\begin{proof}
For a given pair $P,Q$, first compute the minimum, skipping
the pair if $\pin{P}{Q}$ is empty. For each $v\notin P\cup Q$
repeat the call with $Q$ replaced by $Q\cup\{v\}$. The element $v$
belongs to the least minimizer precisely when this makes the
family empty or raises the minimum. The least minimizer is $P$
together with these $v$. This takes at most $n+1$ calls per pair.
There are at most $(n+1)^{2h}$ pairs.
\end{proof}

\subsection{Finding an optimum for each label}

\begin{proof}[Proof of \cref{thm:main} assuming \cref{thm:positive}]
Run $\En(h(m))$, where $h(m)=12(m-1)$. For each label $r$, return a
cheapest candidate $X$ of label $r$ and its value, or $+\infty$
if none occurs. By \cref{lem:isolation}, every inclusion-minimal
optimum occurs in the list.

By \cref{lem:least}, with the minimization oracle implemented as in \cref{lem:implementation}, the cost is
$(2+|V|+|E|)^{O(m)}$. Only sets and values pass between calls, so the
register sizes of \cref{sec:implementation} stay polynomial.
\end{proof}

\section{Transversals of positive sets (proof of Theorem~\ref*{thm:positive})}\label{sec:transversal}

This section proves \cref{thm:positive}, used in \cref{sec:algorithm},
\cref{sec:applications}, and \cref{sec:localproof}. \Cref{clm:trim} is reused in
\cref{sec:limitations,sec:localproof}, and \cref{lem:scale,lem:sumset}
in \cref{sec:localproof}.

Let $G$,
$\cL$, $F$, and $g$ satisfy the hypotheses of \cref{thm:positive}.
Recall that $X\in\cL$ is positive if $F(X)>0$, and minimal positive if
it is positive and no proper subset of $X$ in $\cL$ is positive.
For $J\subseteq V$ let $\cL_J=\pin{\emptyset}{J}$, the members
avoiding $J$, a ring family containing $\emptyset$. Write $\tau$ for the
\emph{transversal number} of the positive sets of $\cL$, the minimum size of
a set meeting all of them. Excluding $j$
elements  lowers the transversal number by at most $j$.

For $J\subseteq V$ let $T_J$ be the union of the minimal positive
sets avoiding $J$, which are the minimal positive sets of $\cL_J$.
Then $T_J\in\cL$.

\begin{proof}[Proof of \cref{thm:positive} assuming \cref{lem:scale,lem:regions,lem:exchange}]
For $m=1$ there are no positive sets. Let $m\ge2$, assume the
result for smaller groups, and suppose that $\tau>12(m-1)$.

Put $b=4(m-1)+1\le\tau$. \Cref{lem:scale} gives a set $J_0$ of
fewer than $b$ elements and $\delta>0$ with $F(T_J)\ge(b-|J|)\delta$
for all $J$ and equality at $J_0$. Write $T=T_{J_0}$, $M=F(T)$, and $N_v=T_{J_0\cup\{v\}}$. Inequality \eqref{eq:trim} gives
$M-F(N_v)\le\delta$ for every $v\in V$.

Excluding $J_0$ leaves transversal number more than $8(m-1)$, since
$|J_0|\le4(m-1)$. So \cref{lem:regions} applies with $J=J_0$. It builds a member $U\subseteq T$ and $2(m-1)$
disjoint sets $D_i\subseteq U$, two for each nonzero character, with the character nonzero on their labels. \Cref{lem:exchange} needs two sets per character because \cref{lem:onepin} loses a factor of two.

\Cref{lem:exchange} chooses one element in each $D_i$ and shows that
every member $X$ avoiding these $2(m-1)$ elements has
$F(X)\le2(m-1)\delta$. Return to the original family and exclude only
the set $J_1$ of chosen elements. Then $T_{J_1}$ avoids $J_1$, so
$F(T_{J_1})\le2(m-1)\delta$, while \cref{lem:scale} gives
$F(T_{J_1})\ge(b-2(m-1))\delta=(2m-1)\delta$, a contradiction.
\end{proof}

\subsection{Minimal positive sets and the values of their unions}

\begin{lemma}[Unions of minimal positive sets]\label{clm:trim}
Let $V$ be a finite set, let $\cL\subseteq2^V$ be a ring family containing $\emptyset$, and let
$F\colon\cL\to\R$ be supermodular with $F(\emptyset)=0$. Every union
of minimal positive sets maximizes $F$ among its subsets in $\cL$,
and has positive value if it is nonempty.
\end{lemma}
\begin{proof}
Starting with any such subset $X$, adjoin in turn the minimal
positive sets $R$ forming the union. If $R\not\subseteq X$, then
$X\cap R\subsetneq R$, so $F(X\cap R)\le0$ by minimality and
$F(X\cup R)\ge F(X)+F(R)-F(X\cap R)>F(X)$. Starting
at $X=\emptyset$ shows that a nonempty union has positive value.
\end{proof}

\begin{lemma}[Values after excluding elements]\label{lem:scale}
Let $V$ be a finite set, let $\cL\subseteq2^V$ be a ring family containing $\emptyset$, and let $F\colon\cL\to\R$ be supermodular with $F(\emptyset)=0$. For
$J\subseteq V$ let $T_J$ be the union of the minimal positive sets
avoiding $J$, and let $\tau$ be the transversal number of the
positive sets. For an integer $1\le b\le\tau$ put
\[
       \delta=\min_{|J|<b}\frac{F(T_J)}{b-|J|},
\]
and let $J_0\subseteq V$ with $|J_0|<b$ attain this minimum. Then $\delta>0$, and for every $J\subseteq V$,
\begin{equation}\label{eq:floor}
       F(T_J)\ge (b-|J|)\delta .
\end{equation}
Write $T=T_{J_0}$, $M=F(T)$, and $N_v=T_{J_0\cup\{v\}}$, the union of the minimal positive sets of $\cL_{J_0}$ that avoid $v$. For every
$v\in V$ and every $X\in\cL$ contained in $T$,
\begin{equation}\label{eq:trim}
       F(X)-F(X\cap N_v)\le M-F(N_v)\le\delta .
\end{equation}
\end{lemma}
\begin{proof}
For $|J|<b$ some minimal positive set avoids $J$, so the
ratios are positive by \cref{clm:trim}. For $|J|\ge b$ the
bound \eqref{eq:floor} follows from $F(T_J)\ge0$ (\cref{clm:trim} for $\cL_J$).
Since $F(T_{J_0})=(b-|J_0|)\delta$, applying \eqref{eq:floor} to
$J=J_0\cup\{v\}$, of size at most $|J_0|+1$, gives $M-F(N_v)\le\delta$. The first inequality
in \eqref{eq:trim} follows from supermodularity and
$F(X\cup N_v)\le M$ (\cref{clm:trim}).
\end{proof}

\subsection{Disjoint sets with nonzero labels}\label{sec:profiles}

Recall that a character of $G$ is a homomorphism $\chi\colon G\to\Q/\Z$;
by duality for finite abelian groups there are $m$ of them.

\begin{lemma}[Disjoint sets with nonzero labels]\label{lem:regions}
Let $G$, $\cL$, $F$, and $g$ be as in \cref{thm:positive}, let
$m\ge2$, and assume that \cref{thm:positive} holds for groups of
smaller order. Let $J\subseteq V$ be such that the family $\cR$ of
minimal positive sets of $\cL_J$ has transversal number at least
$8(m-1)$. Put
$T=\bigcup\cR$, $M=F(T)$, and
$N_v=\bigcup\{X\in\cR:v\notin X\}$, and let $\delta>0$ satisfy
$M-F(N_v)\le\delta$ for all $v\in V$. Then there is a member $U\in\cL_J$ contained in $T$, with $2(m-1)$ pairwise disjoint subsets $D_i$. Each $D_i$ has a character $\chi_i$ that is nonzero on $g(D_i)$, each nonzero character occurs exactly twice, and the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each $D_i=U\setminus N_i$ for some $N_i\in\cL_J$ contained in
$T$ with $F(N_i)\ge M-\delta$.
\item The set $U$ consists of those elements of $T$ outside at most one $N_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
For each $v\in T$ record its
\emph{profile} $\cP(v)=\{X\in\cR:v\in X\}$. Write $C_\cP$ for the set of
elements with profile $\cP$, an atom of the set algebra on $T$ generated by
$\cR$, and give $\cP$ the label $g(C_\cP)$.
Let $v\in C_\cP$. An atom lies inside or is
disjoint from each member of $\cR$, hence inside or disjoint from the
union $N_v$. So $C_{\cP'}\subseteq N_v$ exactly when some member of $\cR$ containing
$C_{\cP'}$ avoids $v$, that is, when $\cP'\not\subseteq\cP$.

\begin{stepclaim}[Choosing profiles]\label{clm:profiles}
We can assign two profiles to each nonzero character so that
all $2(m-1)$ profiles are pairwise incomparable and every profile $\cP$
assigned to $\chi$ satisfies $\chi(g(C_\cP))\ne0$.
\end{stepclaim}
\begin{proof}
Scan the profiles in order of nonincreasing size. A profile contained in a chosen one is \emph{skipped}. For any other profile $\cP$, if some nonzero character $\chi$ with fewer than two profiles satisfies $\chi(g(C_\cP))\ne0$, assign $\cP$ to such a $\chi$ and call
$\cP$ \emph{chosen}; otherwise call $\cP$ \emph{unused}. Each atom is
called chosen, skipped, or unused according to its profile. The chosen profiles are
pairwise incomparable: a profile reached later is no larger than any already chosen, so it cannot strictly contain one; not being skipped, it is not contained in one either.

Suppose some nonzero character $\chi$ has fewer than two profiles at the end.
Every unused profile then has label in
$\ker\chi$: when such a profile was reached, $\chi$ had fewer than two, so $\chi$ vanishes on its label. Exclude
one representative of each of the fewer than $2(m-1)$ chosen atoms, keeping the members
of $\cR$ that avoid them. Each
surviving member avoids all chosen atoms, hence also all
skipped atoms, since a member containing a skipped atom also contains
a chosen atom whose profile contains the skipped one.

Consider the ring family of members of $\cL_J$ that are unions
of unused atoms. This family contains
$\emptyset$ and all the surviving members of $\cR$. Give one
element of each unused atom the label of the whole atom, which lies in $\ker\chi$, and give
all other elements label zero. This preserves the label of every
member of the new family. Its members of label zero therefore still
have nonpositive value, and the induction hypothesis for $\ker\chi$ gives a transversal of
size at most $12(|\ker\chi|-1)$ for its positive sets.

But a transversal of the surviving members, together with the fewer than $2(m-1)$
excluded representatives, meets all of $\cR$. So the surviving members
alone require at least $6(m-1)$ elements, which exceeds $12(|\ker\chi|-1)$ since $|\ker\chi|\le m/2$. Hence every nonzero character
receives two profiles.
\end{proof}

Among all assignments satisfying \cref{clm:profiles},
choose $\cP_1,\ldots,\cP_{2(m-1)}$, with $\cP_i$ assigned to the
character $\chi_i$, minimizing $\sum_i|\cP_i|$.
Set $N_i=N_v$ for some $v\in C_{\cP_i}$ and let
$U$ consist of the elements of $T$ outside at most one $N_i$.
Then $U=\bigcup_i\bigcap_{j\ne i}N_j$, so $U\in\cL_J$.
The sets $D_i=U\setminus N_i$ are disjoint and
$F(N_i)\ge M-\delta$ for every $i$ by hypothesis.

Incomparability gives $C_{\cP_i}\subseteq D_i$. Every other atom
in $D_i$ has profile $\cP'\subsetneq \cP_i$ incomparable with all
$\cP_j$ for $j\ne i$. Indeed $\cP'\not\subseteq \cP_j$ because the
atom lies in $N_j$, and $\cP_j\not\subseteq\cP'$, since $\cP'\subseteq\cP_i$
and $\cP_j\not\subseteq\cP_i$. If $\chi_i$
were nonzero on the label of that atom, replacing $\cP_i$ by $\cP'$
would contradict minimality. Thus
$\chi_i(g(D_i))=\chi_i(g(C_{\cP_i}))\ne0$.
\end{proof}

\subsection{A nonzero label at bounded cost}

In \cref{sec:exchange} we must choose an element $v$ of a set $D$ of
nonzero label before knowing which subset of $D$ containing $v$ will be
available for deletion.

\statementspace[4]
\begin{lemma}[Nonzero label at bounded cost]\label{lem:onepin}
Let $D$ be a finite set, let $\cD\subseteq2^D$ be a ring family containing $D$, and let
$c\colon\cD\to\R_{\ge0}$ be submodular. Give the elements additive
labels $g_v$ in an abelian group with $g(D)\ne0$. There is an element
$v\in D$ such that every $X\in\cD$ containing $v$ contains some
$Y\in\cD$ with
\[
             g(Y)\ne0,\qquad c(Y)\le2c(X).
\]
\end{lemma}
\begin{proof}
Call $X\in\cD$ \emph{bad} if it contains no such $Y$.
Every bad set has label zero, since otherwise $Y=X$ works. Suppose,
for contradiction, that the bad sets have union $D$. Take a smallest collection $X_1,\ldots,X_{i^*}$ of them whose union
$\bigcup_jX_j$ has nonzero label. The collection has at least two members, and every proper
nonempty subunion has label zero. Put $O_i=X_i\cap\bigcup_{j\ne i}X_j$.
Both sets in this intersection have label zero, so additivity gives
\[
       g(O_i)=g(X_i)+g\Bigl(\bigcup_{j\ne i}X_j\Bigr)-g\Bigl(\bigcup_jX_j\Bigr)
             =-g\Bigl(\bigcup_jX_j\Bigr)\ne0 .
\]
Put
$O_i^-=X_i\cap\bigcup_{j<i}X_j$ for $i>1$ and
$O_i^+=X_i\cap\bigcup_{j>i}X_j$ for $i<i^*$. Scanning the sets in order,
submodularity gives
\[
        \sum_{i>1} c(O_i^-)
        \le\sum_i c(X_i)-c\Bigl(\bigcup_jX_j\Bigr)
        \le\sum_i c(X_i),
\]
and scanning in reverse order gives the same bound for the
sum of the $c(O_i^+)$. Now $O_1=O_1^+$, $O_{i^*}=O_{i^*}^-$, and
$O_i=O_i^-\cup O_i^+$ for $1<i<i^*$, where submodularity
and $c\ge0$ give $c(O_i)\le c(O_i^-)+c(O_i^+)$. Hence $\sum_i c(O_i)\le 2\sum_i c(X_i)$,
so $c(O_i)\le2c(X_i)$ for some $i$.
Then $X_i$ contains $O_i$, which has nonzero label, contradicting that
$X_i$ is bad. So the bad sets do not cover $D$, and
any $v\in D$ outside all of them works.
\end{proof}

\subsection{Covering the group by subset sums}

In \cref{sec:exchange} a prescribed label must be reached as a sum of labels of disjoint deletions, at most one for each nonzero character.

For $A\subseteq G$ let $\stab(A)=\{a\in G:A+a=A\}$ be its
stabilizer, a subgroup of $G$.

\begin{lemma}[Greedy selection of summands]\label{lem:sumset}
Let $G$ be a finite abelian group, let $(A_j)_{j\in I}$ be a finite list of subsets of $G$ containing $0$, and let $A$ be their sumset. Go through the sets in any given order and keep $A_j$ exactly
when it enlarges the sumset of the sets kept so far, initially $\{0\}$. Then at most
$|A|-1$ sets are kept, their sumset is $A$, and every discarded set
lies in $\stab(A)$.
\end{lemma}
\begin{proof}
The kept sumset grows strictly from $\{0\}$ to at most $|A|$
elements, so at most $|A|-1$ sets are kept. If $A_j$ is discarded
when the kept sets have sumset $A'$, then $A'\subseteq A'+A_j$ since
$0\in A_j$, and equal sizes give $A'+a=A'$ for every $a\in A_j$. So the kept sumset always equals the sumset of all sets processed so
far, and finally equals $A$. Since $A$ is $A'$ plus the sets after
$A_j$, each $a\in A_j$ fixes $A$, so every discarded set lies in $\stab(A)$.
\end{proof}

\statementspace
\begin{lemma}[Subset sums]\label{lem:characters}
Let $G$ be a finite abelian group, and for each nonzero character
$\chi$ of $G$ let $a_\chi\in G$ satisfy
$\chi(a_\chi)\ne0$. Then every element of $G$ is a sum
$\sum_{\chi\in I}a_\chi$ for some set $I$ of nonzero characters.
\end{lemma}
\begin{proof}
Let $\Sigma$ be the set of these sums and $K=\stab(\Sigma)$. Since
$\Sigma$ is a union of $K$-cosets, its image in $G/K$ has trivial
stabilizer. The following estimate for the size of this image is a special case of Kneser's addition theorem~\cite{Kneser}. We give a direct argument. Apply \cref{lem:sumset} to the sets $\{0,a_\chi+K\}$ in
this quotient. A discarded set lies in the trivial stabilizer of the image of
$\Sigma$, so every set $\{0,a_\chi+K\}$ with $a_\chi\notin K$ is
kept. Hence the image of $\Sigma$ has size at least one plus the
number of characters $\chi$ with $a_\chi\notin K$. By duality for finite abelian groups, exactly $|G/K|-1$ nonzero
characters vanish on $K$, and each has $a_\chi\notin K$, since
$\chi(a_\chi)\ne0$. Thus the image is all of $G/K$, giving
$\Sigma=G$.
\end{proof}

\subsection{Correcting the label by a deletion}\label{sec:exchange}

\begin{lemma}[Label correction]\label{lem:exchange}
In the setting of \cref{lem:regions}, with $U$, $D_i$, $N_i$, and
$\chi_i$ as given there, one can choose one element of each $D_i$ such that every $X\in\cL$ avoiding these $2(m-1)$ elements
satisfies $F(X)\le2(m-1)\delta$.
\end{lemma}
\begin{proof}
Define the family of allowed deletions from $U$ and their \emph{loss} by
\[
 \mathcal Y=\{Y\subseteq U:U\setminus Y\in\cL\},\qquad
 c(Y)=F(U)-F(U\setminus Y).
\]
Then $c$ is submodular on the ring family $\mathcal Y$, and $c(\emptyset)=0$.
For $X\in\cL$ put $W=U\setminus X$. Then $W\in\mathcal Y$. For
$Y\subseteq W$ the intersection $X\cap(U\setminus Y)$ equals $U\setminus W$, which has
value $F(U)-c(W)$. So supermodularity gives
\begin{equation}\label{eq:join}
   F\bigl(X\cup(U\setminus Y)\bigr)\ge F(X)+c(W)-c(Y)
                   \qquad(Y\in\mathcal Y,\ Y\subseteq W).
\end{equation}
It suffices to find $Y\in\mathcal Y$ with
$Y\subseteq W$, $g(Y)=g(X\cup U)$, and $c(Y)\le c(W)+2(m-1)\delta$. Then $X\cup(U\setminus Y)$ has label zero, since $Y$ avoids $X$. So its value is at most zero, and \eqref{eq:join} gives $F(X)\le2(m-1)\delta$.

\Cref{lem:onepin} needs a nonnegative function, so choose $U_i\in\cL$ with $U\setminus D_i\subseteq U_i\subseteq U$
maximizing $F$. Let $\cD_i=\{Y\in\mathcal Y:Y\subseteq D_i\}$, a ring family with largest
member $D_i$, since $U\setminus D_i=U\cap N_i\in\cL$ by
\cref{lem:regions}(i). Define the shifted loss
\[
 c_i(Y)=F(U_i)-F(U\setminus Y)\qquad(Y\in\cD_i).
\]
Then $c_i\ge0$, since $U\setminus Y$ lies between $U\setminus D_i$
and $U$. Also $c_i=c+\bigl(F(U_i)-F(U)\bigr)\ge c$, since $U$ itself was a
candidate for $U_i$.

Now use \cref{lem:onepin} with the function $c_i$ and labels $\chi_i\circ g$ to
choose $v_i\in D_i$. For any $X\in\cL$ avoiding all $v_i$, the subset
$W_i=D_i\cap W=D_i\setminus X$ contains $v_i$ and belongs to $\cD_i$ by
intersection. For each nonzero character order its two sets
$D_i,D_j$ so that $c_i(W_i)\le c_j(W_j)$; the order depends on $X$,
but the elements $v_i$ do not. Applying \cref{lem:onepin}
in $\cD_i$ gives a deletion $Y_i\in\cD_i$ inside $W_i$ with
\[
    \chi_i(g(Y_i))\ne0,\qquad
    c_i(Y_i)\le 2c_i(W_i)\le c_i(W_i)+c_j(W_j).
\]
Thus each nonzero character gets a deletion $Y_i$ inside the first set $D_i$ of its pair (\cref{fig:regions}). By \cref{lem:characters} we may choose a set $I$ of indices of these
deletions whose labels sum to $g(X\cup U)$. Put $Y=\bigcup_{i\in I}Y_i$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.94cm,y=.83cm,font=\small]
 \fill[ink!6] (0,0) rectangle (11.8,2.95);
 \foreach \x in {.35,4.03,7.71}{
   \fill[accent!12] (\x,.34) rectangle ++(3.15,2.27);
   \fill[ink!14] (\x,.34) rectangle ++(3.15,.78);
 }
 \fill[ink!14] (-.6,-.37) rectangle (12.45,1.12);
 \draw[ink,dashed,thick] (-.6,-.37) rectangle (12.45,1.12);
 \draw[ink,thick] (0,0) rectangle (11.8,2.95);
 \foreach \x in {.35,4.03,7.71}{
    \draw[accent,thick] (\x,.34) rectangle ++(3.15,2.27);
 }
 \filldraw[fill=rust!18,draw=rust,thick] (.72,1.48) rectangle (2.08,2.31);
 \node[text=rust] at (1.4,1.9) {$Y_i$};
 \node[text=accent] at (2.81,1.91) {$W_i$};
 \node[text=accent] at (5.61,1.91) {$W_j$};
 \node[text=accent] at (9.29,1.91) {$\cdots$};
 \node[text=ink] at (1.92,.72) {$D_i\cap X$};
 \node[text=ink] at (5.61,.72) {$D_j\cap X$};
 \node[text=ink] at (9.29,.72) {$\cdots$};
 \node[above,text=ink] at (11.49,2.95) {$U$};
 \node[right,text=ink] at (12.45,.35) {$X$};
\end{tikzpicture}
\caption{For the two sets $D_i,D_j$ of one character, with $c_i(W_i)\le c_j(W_j)$,
we choose $Y_i$ inside $W_i=D_i\setminus X$. Deleting $Y_i$
from $U$ preserves $U\cap X$. The outer solid box is $U$, the dashed box is $X$, and the large inner boxes represent the sets $D_i$.}\label{fig:regions}
\end{figure}

Each pair $D_i,D_j$ contributes at most $c_i(W_i)+c_j(W_j)$ to the
sum of the $c_i(Y_i)$, and every $c_i$ is nonnegative. Since the $Y_i$
are disjoint, submodularity and $c(\emptyset)=0$ therefore give
\begin{equation}\label{eq:cYI}
        c(Y)\le\sum_{i\in I}c(Y_i)\le\sum_{i\in I} c_i(Y_i)
               \le\sum_{i=1}^{2(m-1)} c_i(W_i).
\end{equation}
To compare with $c(W)$, adjoin the full sets $D_i$ to $W$
one at a time; all these sets lie in the ring family $\mathcal Y$. Since the $D_i$ are disjoint, each intersects the current set in $W_i$, so
by submodularity the increase is at most
$c(D_i)-c(W_i)=c_i(D_i)-c_i(W_i)$. Deleting $W\cup\bigcup_iD_i$ from $U$ leaves a member of $\cL_J$ inside $T$, of value at most $M$ by \cref{clm:trim} for $\cL_J$. So this deletion has loss at least $F(U)-M$, and hence
\begin{equation}\label{eq:lossU}
   F(U)-M\le c(W)+\sum_i\bigl(c_i(D_i)-c_i(W_i)\bigr).
\end{equation}

\statementspace[4]
\begin{stepclaim}[Shifted loss of deleting the sets $D_i$]\label{clm:total}
We have $\sum_ic_i(D_i)\le 2(m-1)\delta+F(U)-M$.
\end{stepclaim}
\begin{proof}
The set $U\setminus D_i=U\cap N_i$ lies in both $U_i$ and $N_i$, and
$U_i\subseteq U$. So $U_i\cap N_i=U\setminus D_i$, and
supermodularity gives $c_i(D_i)\le F(U_i\cup N_i)-F(N_i)$.
Replace two incomparable sets among the $U_i\cup N_i$ by their union
and intersection until the sets are nested; this ends, since the sum of the squared sizes increases at each step. All sets stay in $\cL_J$ and every element is covered as often as
before; by supermodularity the sum of the values of $F$ does not
decrease.

So the $j$th largest of the $2(m-1)$ nested sets
consists of the elements covered at least $j$ times. The
$(2m-3)$rd largest, the second smallest, is $U$.
Indeed, by \cref{lem:regions}(ii) and $N_i\subseteq T$, the elements covered by at least $2m-3$ of the $N_i$ form $U$, and adding $U_i\subseteq U$ to each $N_i$ does not change this set. All other nested sets
have value at most $M$, by \cref{clm:trim} applied to $\cL_J$. Hence
$\sum_i(c_i(D_i)+F(N_i))\le\sum_iF(U_i\cup N_i)\le F(U)+(2m-3)M$,
and $F(N_i)\ge M-\delta$ gives
\[
   \sum_i c_i(D_i)
      \le (2m-3)M+F(U)-2(m-1)(M-\delta)
      = 2(m-1)\delta + F(U)-M.\qedhere
\]
\end{proof}

Combining \eqref{eq:cYI} and \eqref{eq:lossU} with \cref{clm:total} gives
\[
                c(Y)-c(W)\le \sum_ic_i(D_i)+M-F(U)\le2(m-1)\delta.
\]
The deletions in $I$ are disjoint, so $Y$ has label $g(X\cup U)$.
\end{proof}

\section{The exact bound for groups of prime-power order}\label{sec:limitations}

This section proves the exact transversal bound for groups of
prime-power order (\cref{prop:pgroups}); \cref{sec:localproof} reuses
it with \cref{lem:polynomial}. We adapt
Olson's group-algebra argument for zero-sum
subsequences~\cite{Olson}. 

\statementspace
\begin{proposition}[Exact bound for prime-power order]\label{prop:pgroups}
For $G=\bigoplus_i\Z/\ell^{\mu_i}\Z$ with $\ell$ prime, the least bound
on $|P|$ for which \cref{thm:positive} holds for every instance over $G$
is $h^*(G)=\sum_i(\ell^{\mu_i}-1)$.
\end{proposition}

\statementspace[5]
\begin{lemma}[Polynomial test for a transversal]\label{lem:polynomial}
Let $V$ be a finite set, let $\mathcal F$ be a family of nonempty subsets of $V$, and let
$z(X)\in\{0,1\}^V$ have entries $z_v(X)=\ind_{v\notin X}$. If a
polynomial $\Psi$ over a field satisfies
$\Psi(z(\emptyset))=1$ and $\Psi(z(\textstyle\bigcup\mathcal F'))=0$ for every nonempty $\mathcal F'\subseteq\mathcal F$,
then $\mathcal F$ has a transversal of size at most $\deg\Psi$.
\end{lemma}
\begin{proof}
The hypotheses give
\[
     \sum_{\mathcal F'\subseteq\mathcal F}(-1)^{|\mathcal F'|}\Psi(z(\textstyle\bigcup\mathcal F'))=1.
\]
Expand $\Psi$ into monomials and split the sum accordingly.
A monomial whose support avoids some $X\in\mathcal F$ contributes zero,
since it takes the same value on the unions for $\mathcal F'$ and $\mathcal F'\cup\{X\}$
whenever $X\notin\mathcal F'$. Since the sum is $1$, some monomial contributes a nonzero amount, so its support meets every member of $\mathcal F$ and has size at most $\deg\Psi$.
\end{proof}

\begin{proof}[Proof of \cref{prop:pgroups}]
In the group algebra $\F_\ell[G]$ let $e_a$ denote the basis element
indexed by $a\in G$, so $e_a e_{a'}=e_{a+a'}$ and $e_0=1$.
Let $a_i$ be the standard generators of the cyclic factors. By the
Frobenius identity $(e_{a_i}-1)^{\ell^{\mu_i}}=e_{\ell^{\mu_i}a_i}-1=0$.
Every $1-e_a$ lies in the ideal generated by the elements
$e_{a_i}-1$, since $e_a$ is a product of powers of the
$e_{a_i}$. A product of more than $h^*(G)$ elements of this ideal
vanishes: expanded in the generators, each term contains some
$e_{a_i}-1$ at least $\ell^{\mu_i}$ times.

The polynomial
\[
               \prod_{v\in V}\bigl(e_{g_v}+(1-e_{g_v})z_v\bigr)
\]
takes the value $e_{g(X)}$ at $z(X)$. Its terms of degree greater than
$h^*(G)$ vanish, since their coefficients are products of more than
$h^*(G)$ elements of this ideal.
Taking the coefficient of $e_0$ gives a multilinear polynomial
over $\F_\ell$ indicating $g(X)=0$. Brakensiek, Gopi, and Guruswami~\cite[Lemma~3.8 and Proposition~3.9]{BGG} obtain the same degree bound.

Every nonempty union of minimal positive sets is positive
(\cref{clm:trim}), so it has nonzero label. Applying \cref{lem:polynomial} to these
minimal sets gives a transversal of size at most $h^*(G)$ for all
positive sets.

For equality take $\ell^{\mu_i}-1$ elements labeled $a_i$ for each $i$ and
use $F(X)=|X|$ on the full power set. Only the empty set has label zero,
and each singleton must be met.
\end{proof}

By \cref{lem:isolation,lem:least}, $\En(h^*(G))$ suffices
in \cref{thm:main} for groups of prime-power order. For
$G=(\Z/q\Z)^k$ with $q$ a prime power we recover the depth $k(q-1)$
of N\"agele, Sudakov, and Zenklusen~\cite[Theorems~4.2 and~4.3]{NSZ}. The depth $h^*(G)$ is also
necessary for the enumeration, by the argument for cyclic groups in
\cref{sec:intro} applied to the example attaining equality.

\section{Congruences, cuts, and integer potentials}\label{sec:applications}

This section derives \cref{cor:weighted,cor:cuts} from
\cref{thm:main} and its proof, and states \cref{prop:heights}, proved
in \cref{sec:heights}; \cref{sec:depth} reuses \cref{clm:cut}.

\begin{corollary}[Several congruences with integer coefficients]\label{cor:weighted}
For fixed positive integers $q_1,\ldots,q_k$ and arbitrary integer
coefficients $\xi_{iv}$, there is a deterministic strongly polynomial
algorithm to minimize $f$ as in \cref{thm:main} subject to
\[
       \left(\sum_{v\in X} \xi_{iv}\bmod q_i\right)_{i=1}^k\in \Omega
       \qquad\text{for any given }\Omega\subseteq\bigoplus_i\Z/q_i\Z .
\]
It uses one division with remainder per coefficient (\cref{sec:implementation}).
\end{corollary}
\begin{proof}
Use the residue vectors of the coefficients as labels. Take the least $\operatorname{opt}(r)$ over $r\in\Omega$, reporting
infeasibility if none is finite.
\end{proof}

\subsection{Cuts and closures (proof of Corollary~\ref*{cor:cuts})}\label{sec:cutproof}

In a digraph with rational capacities $c_{uv}\ge0$, rational
vertex weights $w_v$, and labels $\lambda_v\in G$, let $X$ be the
selected side of a cut, and minimize
\begin{equation}\label{eq:cut}
              \sum_{uv}c_{uv}\ind_{u\in X,\ v\notin X}
                     -\sum_{v\in X}w_v .
\end{equation}

\begin{lemma}[Minimum cut with inclusions, exclusions, and implications]\label{clm:cut}
For a digraph with rational capacities $c_{uv}\ge0$ and rational weights $w_v$, and for
any inclusions, exclusions, and implications on the selected side $X$, one
directed minimum cut either finds such an $X$ minimizing
the objective \eqref{eq:cut} or shows that none exists.
\end{lemma}
\begin{proof}
We use Picard's reduction of maximum-weight closure to minimum cut~\cite{Picard}, retaining the original arcs to account for the cut capacity.
Add arcs of capacity $|w_v|$ from a new source to each vertex
of positive weight and from each vertex of negative weight to a
new sink. This gives \eqref{eq:cut} plus the sum of positive
weights. Let $c_\infty$ be one more than the total capacity so far.
Use capacity $c_\infty$ on each implication arc, on arcs from the source
to required vertices, and on arcs from excluded vertices to the
sink. The minimum is
less than $c_\infty$ exactly when the requirements can be satisfied, in which
case the source side restricted to the original vertices is optimal.
The new capacities have polynomial bit length.
\end{proof}

\begin{proof}[Proof of \cref{cor:cuts}]
The arc indicator $\ind_{u\in X}-\ind_{\{u,v\}\subseteq X}$ is
submodular and the inclusions, exclusions, and implications define a ring family. So the
proof of \cref{thm:main} applies, with \cref{clm:cut} implementing
the minimization oracle in \cref{lem:least} instead of
\cref{lem:implementation}. For nonempty proper cuts
we optimize over ordered pairs of distinct vertices forced in and out,
respectively, reporting infeasibility if no pair is feasible.
\end{proof}

\subsection{Integer potentials}

We now allow integer potentials in place of the $0/1$ incidence vectors of cuts.
Consider $\varphi\in\Z^V$ with $\varphi_o=0$ at a fixed vertex $o\in V$, and let
$\cL$ be described by implications alone, so $\emptyset,V\in\cL$.
The inequalities $\varphi_u\le \varphi_v$ on implications $uv$ are equivalent
to requiring $X_j(\varphi)=\{v:\varphi_v\ge j\}\in\cL$ for all $j\in\Z$.
For a submodular $f$ on $\cL$ with $f(\emptyset)=0$, consider its
Lov\'asz extension~\cite{Lovasz}
\begin{equation}\label{eq:extension}
       \widehat f(\varphi)
          =\sum_{j>0} f(X_j(\varphi))
              +\sum_{j\le0}\bigl(f(X_j(\varphi))-f(V)\bigr).
\end{equation}
Only levels $\min_v \varphi_v<j\le\max_v \varphi_v$ contribute. For the objective \eqref{eq:cut} this gives
\[
  \sum_{uv}c_{uv}\max(0,\varphi_u-\varphi_v)-\sum_v w_v \varphi_v .
\]

\begin{proposition}[Minimization over integer potentials]\label{prop:heights}
Let $G$ be a fixed finite abelian group of order $m$, let $V$ be a finite set, let $\cL\subseteq2^V$ be
a ring family given by implications alone, let $o\in V$, and let
$f\colon\cL\to\Q$ be submodular with $f(\emptyset)=0$, given by a
value oracle. Given $\lambda\in G^V$ and $r\in G$, one can minimize the extension \eqref{eq:extension} over $\varphi\in\Z^V$ with $\varphi_o=0$, $\varphi_u\le \varphi_v$ for
every implication $uv$, and $\sum_v \varphi_v\lambda_v=r$, in
deterministic strongly polynomial time.
The algorithm detects infeasibility and unboundedness. For a finite optimal value there is a minimizer with $\max_v \varphi_v-\min_v \varphi_v\le m-1$.
\end{proposition}

\Cref{sec:heights} reduces the problem to shortest walks from $0$ to $r$ on the elements of $G$, with steps corresponding to members of $\cL$. For a feasible potential $\varphi$, the level sets $X_j(\varphi)$ with $\min_v\varphi_v<j\le\max_v\varphi_v$ give a walk from $0$ to $r$ of the same cost. Conversely, the members along any walk from $0$ to $r$ give a feasible potential of no greater cost (\cref{lem:range}).

\section{Labels and penalties chosen at tables}\label{sec:tables}

We now let a set $X\in\cL$ also determine which further labels are
available, each with a penalty. We arrange them in tables, each
depending on at most $d$ chains for a fixed integer $d\ge1$. \Cref{thm:localopt} bounds the
enumeration depth in terms of $G$ and $d$ alone, by reduction to a
transversal theorem proved in \cref{sec:localproof} (\cref{thm:local}).

A \emph{chain} is an ordered list of distinct elements of $V$
whose intersection with every member of $\cL$ is an initial segment of the list, the segment \emph{selected} by that member. For every lattice homomorphism
$\zeta\colon\cL\to\Z$, taking intersections to minima and unions to
maxima, there is a chain on which the length of the segment selected by
any $X\in\cL$ determines $\zeta(X)$ (\cref{prop:chains}).

A \emph{table} lists options indexed by the lengths of the segments
selected by a set $X\in\cL$ on at most $d$ chains.
We call the tuple of lengths at $X$ the \emph{pattern} of $X$
at that table. If $X,Y$ have patterns $x,y$, then $X\cap Y$
and $X\cup Y$ have patterns $x\wedge y$ and $x\vee y$, their
coordinatewise minimum and maximum.

At each pattern that occurs the table offers a nonempty finite list
of \emph{options} $(a,p)$, each consisting of a label $a\in G$ and a
\emph{penalty} $p\ge0$. One of them is the \emph{default}
option, of penalty zero. Options at different tables are chosen independently, and there are finitely many
tables.

Let $F\colon\cL\to\R$ be supermodular.
For options $(a_j,p_j)$ chosen at $X$ the total label and the value of $F$
minus penalties are
\[
       \lambda_0+\lambda(X)+\sum_j a_j,\qquad F(X)-\sum_j p_j ,
\]
where $\lambda_0\in G$ is an \emph{offset}. The \emph{default label} of $X$
is its total label when every table uses its default; we write $\bar g(X)$ for it.

Replacing $X,Y$ by $X\cap Y,X\cup Y$ increases $F(X)+F(Y)$ by
the nonnegative \emph{slack}
\[
          \Delta_F(X,Y)=F(X\cap Y)+F(X\cup Y)-F(X)-F(Y).
\]
The replacement preserves the sum of the two additive labels.
We impose the following condition separately on each table. For any options $(a,p),(a',p')$ at $X,Y$, the
table must offer options $(a_\cap,p_\cap),(a_\cup,p_\cup)$
at $X\cap Y,X\cup Y$ satisfying
\begin{equation}\label{eq:uncross}
   a_\cap+a_\cup=a+a',
   \qquad p_\cap+p_\cup\le p+p'+\Delta_F(X,Y).
\end{equation}
Labels that depend on $X$ through tables cannot in general be
replaced by additive labels, even under condition \eqref{eq:uncross}
(\cref{prop:localflow}).

\subsection{The transversal and minimization theorems}\label{sec:localtheorems}
\Cref{lem:localisolation} and the induction in \cref{sec:localproof}
need \cref{thm:local} for sets $Z$ larger than $\{0\}$. For $0\in Z\subseteq G$, with $m=|G|$ and $h(m)=12(m-1)$ from
\cref{thm:positive}, put
\begin{equation}\label{eq:B}
              \nu=(d+1)m+h(m)+2dm,\qquad \beta(G,d,Z)=(m-|Z|)(d+2\nu),
\end{equation}
and write $h(m,d)=\beta(G,d,\{0\})$.

\begin{samepage}
\begin{theorem}[Transversal with tables]\label{thm:local}
Let $G$ be a finite abelian group of order $m$ and $d\ge1$ an integer. Let
$V$ be a finite set and $\cL\subseteq2^V$ a ring family containing
$\emptyset$. Take element labels $\lambda\in G^V$, an offset $\lambda_0\in G$, and chains and tables as in \cref{sec:tables},
each table depending on at most $d$ chains. Let $F\colon\cL\to\R$ be
supermodular with $F(\emptyset)=0$, assume the tables satisfy condition
\eqref{eq:uncross} for $F$, and let
$0\in Z\subseteq G$. Suppose the default label of $\emptyset$ is
zero and, for every $X\in\cL$ and every choice of options at $X$ with
$F(X)-\sum_jp_j>0$, the total label lies outside $Z$. Then some set of at most $\beta(G,d,Z)$ elements meets every
$X\in\cL$ with $F(X)>0$.
\end{theorem}
\end{samepage}

Given a submodular $f$ on $\cL$ and a target $r$, choose $X\in\cL$ and
one option $(a_j,p_j)$ offered at $X$ by each table $j$, and minimize
\begin{equation}\label{eq:localmin}
   f(X)+\sum_j p_j\quad\text{subject to}\quad
       \lambda_0+\lambda(X)+\sum_j a_j=r.
\end{equation}

\begin{theorem}[Minimization with tables]\label{thm:localopt}
Let $G$ be a fixed finite abelian group of order $m$ and $d\ge1$ a
fixed integer. Let $V$ be a finite set and $\cL\subseteq2^V$ a ring family, not necessarily containing $\emptyset$. Take element labels $\lambda\in G^V$, an offset $\lambda_0\in G$, a target $r\in G$, and chains and tables as in \cref{sec:tables}, each table depending on at most $d$ chains. Let $f\colon\cL\to\Q$ be submodular, and let the tables
have rational penalties and satisfy condition \eqref{eq:uncross} for $F=-f$.
Suppose the chains, labels, and tables are given explicitly and a
minimization oracle returns, for any sets $P,Q\subseteq V$ of required and excluded elements, a minimizer of $f$ on
$\pin{P}{Q}$ and its value, or reports that $\pin{P}{Q}$ is empty. Put $n=|V|$.
There is a deterministic strongly polynomial oracle algorithm
returning a minimizing set and options for problem \eqref{eq:localmin}, or reporting infeasibility. It uses at most
$(n+1)^{2h(m,d)+1}$ calls to the minimization oracle, each requiring at most $h(m,d)$ inclusions and
$h(m,d)+1$ exclusions. Here $h(m,d)=O(dm^2)$.
\end{theorem}

When $\cL$ and $f$ are given as in \cref{thm:main}, \cref{lem:implementation}
implements the minimization oracle.

For groups of prime-power order one can take depth $d\cdot h^*(G)$ with $h^*(G)$ as
in \cref{prop:pgroups}, even without condition \eqref{eq:uncross}. This depth
cannot be lowered in general (\cref{cor:localp}).

\subsection{Isolating an optimal set (proof of Theorem~\ref*{thm:localopt})}\label{sec:localisolation}

Compared with \cref{sec:algorithm}, the extra step is to
fix the patterns of the tables at which an optimum incurs a positive
penalty.

\statementspace[6]
\begin{lemma}[Isolation with tables]\label{lem:localisolation}
Under the hypotheses of \cref{thm:localopt}, let $S$ be
an inclusion-minimal optimum of problem \eqref{eq:localmin}.
There are $P\subseteq S$ and $Q\subseteq V\setminus S$ with
$|P|,|Q|\le h(m,d)$ such that $S$ is the least minimizer of $f$
on $\pin{P}{Q}$.
\end{lemma}
\begin{proof}

Fix optimal options $(a_j,p_j)$ at $S$. Let $I$ be the set of tables at which
the chosen penalty is positive, and for $j\in I$ let $\tilde a_j$ be the
change in label on reverting table $j$ to its default. No nonempty
sublist of the $\tilde a_j$ sums to zero, since reverting those options
would keep the label $r$ and lower the penalty. Thus the $|I|+1$ prefix sums of the $\tilde a_j$ are distinct, so
the set $\Sigma$ of all subset sums satisfies $|I|+1\le|\Sigma|\le m$.

To fix the patterns at the tables in $I$, require the inclusion of
the last selected element and the exclusion of the first unselected
element on each chain they use, whenever present. This requires
at most $d|I|$ inclusions and $d|I|$ exclusions. Set these tables
aside, fixing their chosen labels $a_j$. At each remaining
table make the chosen option, which has penalty zero, the default at the pattern of $S$;
condition \eqref{eq:uncross} does not refer to defaults.

On the subfamily of $\cL$ satisfying these requirements, the deletions
and additions of \cref{lem:isolation}, on the ground sets $S$ and
$V\setminus S$, give two instances of \cref{thm:local} with
$Z=-\Sigma$.

For deletions, each chain becomes the segment selected by $S$, in reverse order. A deletion $Y$ then selects the removed elements, so on each chain the original length at $S\setminus Y$ is the length at $S$ minus the number of elements of $Y$ on it. For additions, keep the unselected elements of each chain in their original order. On each chain the original length at
$S\cup Y$ is then the length at $S$ plus the number of elements of $Y$ on it.

Each
remaining table offers at $Y$ what it offered at the original pattern
of $S\setminus Y$ or $S\cup Y$. Negate the element labels for
deletions, keep them for additions, and take the offset
$\lambda_0+\sum_{j\in I}a_j+\lambda(S)-r$. Then the total label of
$Y$ is the original total label minus $r$, and the default label of
$\emptyset$, which corresponds to $S$, is zero.

Use the functions $F^-$ and $F^+$ of the proof of
\cref{lem:isolation}, with $\eps\ge0$ chosen below,
\[
       F^-(Y)=f(S)-f(S\setminus Y)+\eps |Y|,\qquad F^+(Y)=f(S)-f(S\cup Y).
\]
Their slacks are those of $-f$, with meet and join interchanged
for deletions, so \eqref{eq:uncross} holds.

For $\eps=0$, take a deletion $Y$ with options at the remaining
tables of total penalty $p$ and new label $-\sigma$ with
$\sigma\in\Sigma$. Reverting the tables of a subset $I'\subseteq I$
with changes summing to $\sigma$ restores the target $r$, so
optimality gives
\[
  f(S\setminus Y)+p+\sum_{j\in I\setminus I'}p_j\ge f(S)+\sum_{j\in I}p_j,
\]
that is, $f(S)-f(S\setminus Y)-p\le-\sum_{j\in I'}p_j\le0$. The same
argument gives $f(S)-f(S\cup Y)-p\le0$ for additions. Suppose
$f(S)-f(S\setminus Y)-p=0$. Then $I'=\emptyset$, as $p_j>0$ for $j\in I$, so $S\setminus Y$ with
these options has label $r$ and the optimal value. For
$Y\ne\emptyset$ this contradicts the minimality of $S$. So for options with total label in $Z$, the value minus the penalties
is nonpositive on both families and negative on nonempty deletions. A sufficiently small $\eps>0$
preserves these strict inequalities by finiteness.

Apply \cref{thm:local} with $Z=-\Sigma$ to both families, requiring
the deletion transversal and excluding the addition transversal.
Since $|Z|\ge |I|+1$, we can include the requirements fixing the
$|I|$ patterns and still use at most
\[
  d|I|+\beta(G,d,-\Sigma)\le d|I|+(m-|I|-1)(d+2\nu)\le h(m,d)
\]
inclusions and as many exclusions. For every $X$ satisfying these inclusions and exclusions,
the argument of
\cref{lem:isolation} gives $f(X)\ge f(S)+\eps |S\setminus X|$,
so $S$ is the least minimizer.
\end{proof}

\begin{proof}[Proof of \cref{thm:localopt} assuming \cref{thm:local}]
Run $\En(h(m,d))$ with the given minimization oracle. For each
candidate $X$, a dynamic program over the tables finds options at $X$
of least total penalty with total label $r$. After table $j$ it
stores, for each $a\in G$, the least penalty of options at the first
$j$ tables whose labels sum to $a-\lambda_0-\lambda(X)$, with a
predecessor to recover them. Keep a candidate $X$ minimizing $f(X)$
plus this penalty. If the problem is feasible,
\cref{lem:localisolation} ensures that the
enumeration lists an inclusion-minimal optimum, so the algorithm
returns an optimum. If no candidate has a finite value, the problem is
infeasible.

\Cref{lem:least} gives both the bound on oracle calls and the
limits on inclusions and exclusions. For each candidate, scanning the chains and the explicit tables
locates its options. The dynamic program then takes at most one
addition and comparison per option and group element, so for fixed
$m$ and $d$ the additional work is polynomial in the number of input
entries.
Each finite stored penalty is a sum of at most one penalty per table, so all
register lengths are polynomial in the input and oracle answer
lengths.
\end{proof}

\appendix
\section{A lower bound on the depth of enumeration}\label{sec:depth}

The bound $m-1$ on the depth, which suffices for prime powers, fails
for modulus six (\cref{prop:six}), even for undirected cuts
(\cref{prop:sixcut}).

\subsection{A lower bound from the Witt design}

\begin{proposition}[Lower bound from the Witt design]\label{prop:six}
There is an integer-valued supermodular function on $2^{[23]}$ vanishing at
$\emptyset$ and strictly negative at every nonempty set of size divisible
by six. Its positive sets have transversal number six. In particular,
the enumeration $\En(5)$ of \cref{sec:oracle} can fail to list an
optimum for a single cardinality congruence modulo six.
\end{proposition}
\begin{proof}
Start with the Witt design $S(5,8,24)$ \cite{Witt}. Its blocks
are eight-element sets on $24$ points, and each five-set lies in
exactly one block. Gow and McGuire~\cite[Lemma~23]{GowMcGuire}
give a construction of this design. Delete one point from the ground set and from
each block containing it. This gives blocks $\mathcal B$ of
sizes $7$ and $8$ on $V=[23]$, still covering every five-set
exactly once. Put $\bar B=V\setminus B$ and define
\[
              F(X)=-|X|+17\sum_{B\in\mathcal B}\ind_{\bar B\subseteq X}.
\]
This function is supermodular since containment indicators are.
Since $|\bar B|$ is $15$ or $16$, the sum vanishes on sets of
size $6$ or $12$. For a set of size $18$ exactly one summand
is nonzero, since the complement of that set lies in a unique
block, so $F(X)=-1$. Hence $F(X)<0$ for every
nonempty $X$ of size divisible by six.

Each $\bar B$ is positive, since $F(\bar B)\ge17-|\bar B|\ge1$,
and every positive set contains some $\bar B$, since $F(X)=-|X|\le0$
otherwise. Every five-set is disjoint from some positive $\bar B$, so five
elements do not meet all positive sets. Extending
a five-set by one element outside its unique block gives a
six-set contained in no block, so it meets every $\bar B$ and hence
every positive set.

The unique minimizer of $-F$ among sets whose size is divisible by
six is the empty set.
A candidate of the enumeration equal to $\emptyset$ is the least minimizer
on some $\pin{P}{Q}$ with $P=\emptyset$ and $|Q|\le5$. But five or fewer
exclusions leave some $\bar B$ with $-F(\bar B)<0$, so the
minimum of $-F$ without the congruence is not attained at $\emptyset$.
\end{proof}

\subsection{Realization by an undirected cut}

\begin{proposition}[Lower bound for undirected cuts]\label{prop:sixcut}
There is an undirected $s$--$t$ cut instance on $4579$ vertices with
nonnegative integer capacities for which $\En(5)$ fails to find a
minimum cut with source side of size one modulo six.
\end{proposition}
\begin{proof}
Give each of the $23$ original vertices of \cref{prop:six} weight $-1$, and add distinct terminals $s,t$ of weight zero, with $s$ required and $t$ excluded. We maximize weight over closures containing $s$ and avoiding $t$. For each block $B$ add six vertices, forced by mutual implications to be selected together, so that they do not change the size modulo six.
Give one of the six weight $17$ and the others zero weight.
Selecting them forces every vertex of $\bar B$.

Counting five-sets in the design before deletion gives
$\binom{24}5/\binom85=759$ blocks and hence $23+2+6\cdot759=4579$
vertices in the cut instance.

For fixed $X$ on the original vertices it is optimal to select
exactly the auxiliary groups with $\bar B\subseteq X$. The resulting
closure has weight $F(X)$ and size congruent
to $|X|+1$ modulo six (counting $s$). Thus $\{s\}$ is the unique optimal closure of size one modulo six.

Any candidate equal to $\{s\}$ comes from a pair $(P,Q)$ with
$|P|,|Q|\le5$ that requires no other vertex
on the source side. For each excluded auxiliary vertex mark an
arbitrary original vertex it implies, and mark every excluded
original vertex. There are at most five marks, so some $\bar B$
avoids them all. Adding $\bar B$ and its six auxiliary vertices to $\{s\}$
respects the exclusions and gives weight $17-|\bar B|\ge1$, strictly greater
than the weight zero of $\{s\}$.

Encode this closure by the directed cut construction in the proof of
\cref{clm:cut}, using $s$ and $t$ as the source and sink. A violated implication costs more than every valid
cut, so the optimum and the argument about exclusions are unchanged.
Finally, for an arc $uv$ write
$2\ind_{u\in X}(1-\ind_{v\in X})
=|\ind_{u\in X}-\ind_{v\in X}|+\ind_{u\in X}-\ind_{v\in X}$. After doubling costs this turns every directed
arc into an undirected edge and two modular terms. Realize the summed
modular terms up to a constant by edges to the terminals, exactly as
in the proof of \cref{clm:cut}. No new vertices are needed.
\end{proof}

\section{Integer potentials (proof of Proposition~\ref*{prop:heights})}\label{sec:heights}

Recall that potentials vanish at the fixed vertex $o$. For $X\in\cL$ let $\ind_X$ be
its incidence vector. The \emph{layer} $\ind^o_X$ of $X$ is $\ind_X$, with cost $f(X)$, if $o\notin X$,
and $\ind_X-\ind_V$, with cost $f(X)-f(V)$, if $o\in X$.

\statementspace[6]
N\"agele, Santiago, and Zenklusen~\cite[Section~4.2]{NSZtu} use uncrossing to obtain a chain of cuts for transposed network matrices. Here we uncross the sets along a walk in $G$ to obtain the level sets of a potential, using submodularity to bound its cost.

\begin{lemma}[Walks and potentials]\label{lem:range}
In the setting of \cref{prop:heights}, for each $X\in\cL$ and every $a\in G$ allow a step from $a$ to
$a+\sum_v(\ind^o_X)_v\lambda_v$ at the cost of the layer $\ind^o_X$.
For any feasible $\varphi$, the level sets $X_j(\varphi)$ with $\min_v\varphi_v<j\le\max_v\varphi_v$ give a walk from $0$ to $r$ of
cost $\widehat f(\varphi)$. Conversely, the sum $\varphi$ of the layers
of any walk from $0$ to $r$ is feasible and $\widehat f(\varphi)$ is at most the
cost of the walk.
\end{lemma}
\begin{proof}
Since $\varphi_o=0$, the vertex $o$ lies in $X_j(\varphi)$ exactly when $j\le0$. So the layers of the level sets $X_j(\varphi)$ with $\min_v\varphi_v<j\le\max_v\varphi_v$ sum to $\varphi$, their steps sum to $\sum_v\varphi_v\lambda_v=r$, and by \eqref{eq:extension} their costs sum to $\widehat f(\varphi)$.
For the converse, the sum $\varphi$ of the layers of a walk from $0$ to $r$ is feasible, since each layer vanishes at $o$ and satisfies the implications, and the steps sum to $r$. Replace any two incomparable sets by their union
and intersection. This preserves the sum of the layers and
does not increase their total cost by submodularity, since
the correction at $o$ is modular. Repeating this ends in a nested list, since the sum of the squared sizes strictly increases at each step. After
discarding $\emptyset,V$, both of cost and layer zero, the sum
$\varphi$ of the layers is, at each $v$, the number of entries of the list
containing $v$ minus the number containing $o$.
Thus, if $\iota$ entries contain $o$, the $i$th largest is
$X_{i-\iota}(\varphi)$. If the list is empty, then $\varphi=0$. Otherwise its largest set is not $V$ and its smallest is not empty, so $\min_v\varphi_v=-\iota$ and $\max_v\varphi_v$ is the number of entries minus $\iota$. Hence the list consists of the level sets $X_j(\varphi)$
with $\min_v\varphi_v<j\le\max_v\varphi_v$, one for each such $j$ (equal sets may repeat). Its total
cost is therefore exactly $\widehat f(\varphi)$.
\end{proof}

\begin{proof}[Proof of \cref{prop:heights}]
Let $\lambda'$ be $\lambda$ with $\lambda_o$ replaced by $\lambda_o-\lambda(V)$.
The layer of $X\in\cL$ has label $\lambda'(X)$ and cost $f(X)-f(V)\ind_{o\in X}$, submodular on $\cL$. After one query
of $f(V)$, one use of \cref{thm:main} gives a cheapest layer of each attainable label; the walks use only these.

Starting from $0$, in round $i=1,\ldots,m-1$ use the preceding
round to compute cheapest walks of at most $i$ steps, storing
predecessors. Deleting cycles from a walk leaves a walk of at most $m-1$ steps between the same elements. If $r$ is unreachable, no feasible potential exists by \cref{lem:range}, and we report infeasibility.

Otherwise, if some layer has negative cost, append its step repeatedly in blocks of $m$ to a walk reaching $r$. Each block returns to $r$ and decreases the cost by a fixed amount, so the problem is unbounded by \cref{lem:range}.

In the remaining case cycles have nonnegative cost, so by \cref{lem:range} the sum $\varphi$ of the layers of a
cheapest walk of at most $m-1$ steps is an optimal potential. Each layer takes values in $\{0,1\}$ or in $\{-1,0\}$, so $\max_v\varphi_v-\min_v\varphi_v\le m-1$. All stored walk costs use at most
$m-1$ terms and no further oracle queries are needed.
\end{proof}

\section{Transversals with tables (proof of Theorem~\ref*{thm:local})}\label{sec:localproof}

This appendix proves \cref{thm:local}, followed by
\cref{cor:localp,prop:chains,prop:localflow}.
The proof is by induction on $m-|Z|$, allowing
the group to vary.
If $Z=G$, the defaults give $F\le0$. We can assume that
the stabilizer $\stab(Z)$ is trivial: if it is
nontrivial, project all labels and $Z$ to the quotient. Since $Z$
is a union of cosets, all assumptions persist. Moreover $m-|Z|$ strictly
decreases, and $\beta(G,d,Z)$ of \eqref{eq:B} does not increase since $\nu$
increases with $m$.

\subsection*{Plan and setup}
Suppose the transversal number of the positive sets of $\cL$ exceeds
$\beta=\beta(G,d,Z)$.
Put $b=\beta-(d+1)m-h(m)$. Since $|Z|<m$, we have
$\beta\ge d+2\nu>(d+1)m+h(m)$, so $0<b<\beta$. As $\beta$ is less
than the transversal number, \cref{lem:scale} applies. Let $J_0$ and
$\delta$ be the set and the minimum ratio from that lemma. Since $|J_0|<b$, the minimal positive sets $\cR$ of $\cL_{J_0}$ have
transversal number at least $(d+1)m+h(m)$. Put $T=\bigcup\cR$,
$M=F(T)$, and $\rho=2dm\delta$. Then $T$, $M$, and the sets $N_v$ are as
in \cref{lem:scale}. Let $\hat\cL$ be the ring family generated by $\cR$ and $\emptyset$.

Call an option \emph{affordable} if its penalty is at most $\rho/2$.
Starting at $\emptyset$, we grow a set $H\subseteq T$ that
\emph{admits total label zero with affordable options}: some choice of
one affordable option per table at $H$ gives total label zero. We grow
it until \cref{lem:grow} no
longer applies, and obtain $F(H)>M-\rho$. The growth preserves the
pattern of the first table that offers two affordable labels. If no
table did so along the way, the defaults would add up like element
labels on the members of $\hat\cL$ contained in $H$. \Cref{thm:positive} would then give a small transversal inside $H$. One element of each of the at most $(d+1)(m-1)$ atoms minimal outside $H$ (defined below) would complete it to a transversal of $\cR$ smaller than assumed. So some table offers two affordable labels at $H$
(\cref{clm:terminal}). Setting aside some tables and fixing their
patterns then replaces $Z$ by a set with more labels (\cref{clm:increase}). As in the proof of
\cref{thm:positive}, we exclude only the elements fixing the patterns and those the induction
hypothesis supplies, not $J_0$, and contradict the lower bound of \cref{lem:scale}.

\subsection*{The ring family $\hat\cL$}
We work in the ring family $\hat\cL$. As in \cref{sec:profiles}, the atoms of the set algebra
on $T$ generated by $\cR$ partition $T$ into sets of elements that
always occur together. Order the atoms by $C\le C'$ if every member of
$\cR$ containing $C'$ contains $C$. Every member of $\cR$ is a downset by the definition of $\le$, and
the union of the atoms $C'\le C$ is the intersection of the members of $\cR$
containing $C$. So the members of $\hat\cL$ are precisely the
downsets.

First, for $H\in\hat\cL$, an
atom $C\not\subseteq H$ is \emph{minimal outside} $H$ if all atoms
strictly below it lie in $H$, that is, if $H\cup C\in\hat\cL$. Every member
not contained in $H$ contains such an atom, namely a minimal atom of
its part outside $H$. So excluding one element of each such atom
leaves $H$ as the largest remaining member of $\hat\cL$.

Second, the largest member avoiding $v$ is the union $N_v$ of the members of $\cR$
avoiding $v$. Indeed, let $v\in T$ (otherwise $N_v=T$). If a downset
avoids $v$ and contains an atom $C$, then the atom of $v$ is not below
$C$, since it would lie in the downset. So some member of $\cR$
contains $C$ and avoids $v$. The largest member avoiding $j$
given elements is the intersection of the corresponding $N_v$;
applying inequality \eqref{eq:trim} once per element shows that its value of
$F$ is at least $M-j\delta$.

\subsection*{A telescoping bound on penalties}\label{sec:patternloss}

\begin{lemma}[Telescoping bound for one table]\label{lem:patternloss}
In the setup of this appendix, fix one table. For each pattern $x$ that occurs in $\hat\cL$, let $N(x)$
be the largest member of $\hat\cL$ of pattern $x$. There is a function $\pi$ on these patterns,
with $0\le\pi\le d\delta$, such that for all such $x,y$,
\[
   \Delta_F\bigl(N(x),N(y)\bigr)\le\pi(x\wedge y)-\pi(x).
\]
\end{lemma}

\begin{proof}
For each chain $i$ the table depends on, let $N_i(j)$ be the largest member
of $\hat\cL$ selecting at most $j$ elements on it. This requires excluding at
most one element, element $j+1$ of the chain, if it exists, so $F(N_i(j))\ge M-\delta$. Also $N_i(j)$ is a
union of members of $\cR$, so it maximizes $F$ among its subsets in
$\cL_{J_0}$ by \cref{clm:trim}.

The largest set of pattern $x$ is $N(x)=\bigcap_i N_i(x_i)$,
taking the empty intersection to be $T$. Every member of
pattern $x$ lies in $N(x)$, and $N(x)$ selects at most $x_i$ elements on chain
$i$ and contains a member of pattern $x$, so its pattern is $x$. By
supermodularity and $F\le M$ on members contained in $T$
(\cref{clm:trim}),
$M-F(N(x))\le\sum_i\bigl(M-F(N_i(x_i))\bigr)$. Set
\[
 \pi(x)=\sum_i\bigl(M-F(N_i(x_i))\bigr)-\bigl(M-F(N(x))\bigr),
\]
so $0\le\pi(x)\le d\delta$.

Starting with $N(x)\cup N(y)$, intersect
successively with $N_i(y_i)$ to obtain $N(y)$. Only indices with
$y_i<x_i$ matter. At such a step the current set $X$ lies in
$N_i(x_i)$, since $N(x)$ and $N(y)$ do. Supermodularity and the maximality of $N_i(x_i)$ among its subsets then give
\[
 F(X)-F(X\cap N_i(y_i))\le F(X\cup N_i(y_i))-F(N_i(y_i))\le F(N_i(x_i))-F(N_i(y_i)).
\]
Summing these inequalities and using $N(x)\cap N(y)=N(x\wedge y)$ gives
\begin{align*}
 \Delta_F(N(x),N(y))
 &\le \sum_{i:y_i<x_i}\bigl(F(N_i(x_i))-F(N_i(y_i))\bigr)
       +F(N(x\wedge y))-F(N(x))\\
 &=\pi(x\wedge y)-\pi(x).\qedhere
\end{align*}
\end{proof}

To \emph{uncross} options $(a,p)$ at $X$ and $(a',p')$ at $Y$, for $X,Y\in\hat\cL$ of patterns $x,y$, apply condition \eqref{eq:uncross} at $N(x),N(y)$. Options depend only on the pattern, so this gives options at $X\cap Y$ and $X\cup Y$, of patterns $x\wedge y$ and $x\vee y$: the \emph{meet option} and the \emph{join option}. Their penalties
satisfy
$p_\cap+p_\cup\le p+p'+\pi(x\wedge y)-\pi(x)$ by
\cref{lem:patternloss}, with $x$ the pattern of the first set. Along a sequence of uncrossings that continues at the
meet these bounds telescope, so the total extra penalty of the whole
sequence is at most $d\delta$.

\subsection*{Growing a set of label zero}\label{sec:grow}

We start with $H=\emptyset$, which admits total label zero with
affordable options since its default label is zero by hypothesis.

\begin{lemma}[One growth step]\label{lem:grow}
In the setup of this appendix, suppose $H\in\hat\cL$ admits total label zero with affordable options.
If more than $(d+1)(m-1)$ atoms are minimal outside $H$, we can
add a nonempty subset of them, retaining total label zero with
affordable options. If a given table offers two distinct affordable
labels at $H$, we can also preserve its pattern.
\end{lemma}
\begin{proof}
At $H$ let $A_j$ be the set of label changes from the default option to an affordable option at table $j$. Each contains zero. Put $A=\sum_j A_j$.
By \cref{lem:sumset} we can reserve at most $m-1$ tables realizing
all changes in $A$, with every unreserved $A_j$ contained in
$\stab(A)$. If we are preserving a table, consider it first in the greedy selection. It offers two distinct affordable labels, so it is reserved.

Atoms minimal outside $H$ are incomparable, so any subset can be
added. Each chain meets at most one of these atoms. An atom $C$
containing an element of the chain outside $H$ contains the first such
element, since $H\cup C$ selects an initial segment and $C$ is the
only atom of $H\cup C$ outside $H$. Discard atoms meeting
chains that the reserved tables depend on, so that every reserved table
keeps its pattern. This discards at most $d(m-1)$
atoms, so more than $m-1$ remain. Choose $m$ remaining atoms.
For each, record the change in the default label $\bar g$ from adding
that atom alone to $H$; reserved tables contribute zero to it. Two of the $m+1$ prefix sums agree,
so a nonempty run of consecutive changes sums to zero.

Add the atoms of this run together. At each unreserved table $j$,
combine the defaults of the single additions by successive
uncrossings, retaining the join option and discarding the
meet option. Each meet is $H$. With a default as the second
input, \eqref{eq:uncross} and \cref{lem:patternloss} give $p_\cap+p_\cup\le p+d\delta$ at each
step, where $p$ is the penalty of the current join option.

Hence the final join option
and all the meet options at this table have total penalty at most $(m-1)d\delta<\rho/2$, so each of these
options is affordable. Each discarded meet option therefore differs in label from the default at $H$ by an
element of $A_j\subseteq\stab(A)$. The uncrossings preserve label sums by \eqref{eq:uncross}, so modulo $\stab(A)$ the final join label is the label of this table's default option at $H$ plus the changes in that label from adding each atom of the run alone.

The element labels add over the disjoint atoms, and the changes recorded for the run sum to zero. Thus the total label under these affordable join options and the reserved defaults lies in $\bar g(H)+\stab(A)$. Since $H$ admits total label zero with affordable options, $-\bar g(H)\in A$.
Since $A+\stab(A)=A$, the negative of the new total label lies in
$-\bar g(H)+\stab(A)\subseteq A$. The reserved tables,
whose patterns and options are as at $H$, can therefore restore zero.
\end{proof}

\subsection*{Finding two affordable labels}\label{sec:twolabels}

Call $H\in\hat\cL$ \emph{rigid} if at each table all affordable
options at $H$ have the same label. Starting at $\emptyset$, apply
\cref{lem:grow} until it no longer applies. The first time the current
set is not rigid, mark a table with two different affordable labels and
preserve its pattern from then on, so that no later set is rigid. Each step strictly enlarges the set,
giving a finite sequence
\[
         \emptyset=H_0\subsetneq H_1\subsetneq\cdots\subsetneq H_{i^*}=H.
\]

\statementspace[5]
\begin{stepclaim}[The final set]\label{clm:terminal}
The set $H$ has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item It admits total label zero with affordable options.
\item Its value satisfies $F(H)>M-\rho$.
\item Some table has two distinct affordable labels at $H$.
\end{enumerate}
\end{stepclaim}
\begin{proof}
Property (a) holds throughout the construction. For (b),
excluding a representative of each atom minimal outside $H$ leaves
$H$ as the largest member of $\hat\cL$. Since \cref{lem:grow} no longer applies, there are at most
$(d+1)(m-1)<2dm$ such atoms. The lower bound $M-j\delta$ shown above for $j$ excluded elements gives
\[
              F(H)\ge M-(d+1)(m-1)\delta>M-\rho.
\]

For (c), suppose, for contradiction, that $H$ is rigid. Then every $H_i$ is
rigid, since the first table with two affordable labels retains its
pattern. We show that the default label is additive inside $H$, so that \cref{thm:positive} applies. First, at each $X\in\hat\cL$ contained in $H$,
every option of penalty at most $d\delta$ has the label of the default option.

To prove this, suppose one table offers two different labels within this bound.
Working backward from $i=i^*$, uncross each of the two current options at
$X\cap H_i$ against the same default option at
\[
            H_i\setminus (X\setminus H_{i-1}).
\]
This set belongs to $\hat\cL$ since the atoms added in step $i$
can be added independently. The meet is $X\cap H_{i-1}$ and the join
is $H_i$. Continue at the meet. Along either sequence the starting penalty at $X$ is at most $d\delta$. By \cref{lem:patternloss} the penalty bounds telescope, so the penalty at the current meet plus the penalties of all join
options so far exceed the initial penalty by at most $d\delta$. Hence every output penalty is at most
$2d\delta\le dm\delta=\rho/2$, since $m\ge2$.
The two join options at $H_i$ are therefore affordable, so they have
the same label since $H_i$ is rigid. Both uncrossings use the same
default and preserve label sums by \eqref{eq:uncross}, so the two
meet options at $X\cap H_{i-1}$ still have distinct labels.
This contradicts rigidity at $\emptyset$.

Second, on the members of $\hat\cL$ contained in $H$, uncrossing defaults preserves the
sum of the two default labels. Indeed, each output has penalty at most
$d\delta$, so by the first fact it has the label of the default option at its set. Hence the default label is modular and vanishes
at $\emptyset$. To see that it is additive on elements, let ${\downarrow}C$ be the principal downset of an atom $C\subseteq H$.
Give one element of $C$ the label $\bar g({\downarrow}C)-\bar g({\downarrow}C\setminus C)$
and the others label zero. Modularity with ${\downarrow}C$ shows that the
increment is the same whenever $C$ is added to a downset.

Every positive set of $\hat\cL$ contained in $H$ has nonzero
default label, so by \cref{thm:positive} at most $h(m)$ elements
meet all such sets. Together with at most $(d+1)(m-1)$
representatives of atoms minimal outside $H$, they meet all of $\cR$,
contradicting its transversal number of at least $(d+1)m+h(m)$.
\end{proof}

\subsection*{Increasing the size of $Z$}\label{sec:enlarge}

At the set $H$ from \cref{clm:terminal}, choose affordable options
giving a label $a\in Z$, minimizing the number of tables at which the chosen option is not the default. Let
$I_0$ be the set of those tables. Such a choice exists
since $0\in Z$. If $I_0\ne\emptyset$, set aside these tables, each
with its chosen option and the default as its alternative. If $I_0=\emptyset$, set
aside one table with two affordable labels (\cref{clm:terminal}(c)), with its default as the chosen option and an affordable option of different label as the alternative. Let $I$ be the set
of tables set aside, so $|I|=\max\{1,|I_0|\}$.

\statementspace[5]
\begin{stepclaim}[Increase in the size of $Z$]\label{clm:increase}
Let $\Sigma$ be the subset sums of the label changes at the tables
in $I$ on switching from the chosen options to their alternatives. Then
\[
              Z'=(Z-a)-\Sigma \quad\text{satisfies}\quad
              0\in Z',\qquad |Z'|\ge |Z|+|I|.
\]
\end{stepclaim}
\begin{proof}
We have $0\in Z'$ since $a\in Z$ and $0\in\Sigma$. For $I_0=\emptyset$,
$Z'$ is the union of two translates of $Z$, which differ since
$\stab(Z)$ is trivial. Let $I_0\ne\emptyset$ and let $\sigma^*\in\Sigma$ be the sum
of all $|I_0|$ changes. By minimality of $I_0$, no nonempty sublist of
the changes sums to an element of $Z-a$. Hence the $|I_0|$ nonempty
prefix sums lie outside $Z-a$, and they are pairwise distinct,
since otherwise a nonempty sublist sums to $0\in Z-a$. Complementing subsets gives $\sigma^*-\Sigma=\Sigma$, so $Z'+\sigma^*=(Z-a)+\Sigma$. This set contains $Z-a$, as $0\in\Sigma$, and the $|I_0|$ prefix sums, as $0\in Z-a$. Hence $|Z'|\ge|Z|+|I_0|$.
\end{proof}

\begin{proof}[Conclusion of the proof of \cref{thm:local}]
In the original family $\cL$, exclude the first element missing
from $H$ on each chain of the tables in $I$, if present. These at
most $d|I|$ excluded elements fix the patterns of the tables in $I$ on supersets of $H$.
For the supersets $H\cup X$ in $\cL$ that avoid them,
with $X\subseteq V\setminus H$, the sets $X$ form a ring family with chains shortened by the segments
selected by $H$. Retain the tables outside $I$ and take the offset $\lambda_0+\lambda(H)+\sum_{j\in I}a_j-a$, where $a_j$ is the label of the chosen option at $j$. The retained tables lie outside $I_0$, so the default label at $X=\emptyset$ is zero.

Using the chosen option or its alternative at each table in $I$ costs at most $|I|\rho/2$ in total. The chosen options at $I$
and the defaults elsewhere give the label $a\in Z$ at $H$, so $F(H)$ is at most their penalty, hence at most $|I|\rho/2$.
Define the new function by $F'(\emptyset)=0$ and
$F'(X)=F(H\cup X)-|I|\rho/2$ for $X\ne\emptyset$. Since
$F(H)-|I|\rho/2\le0$, this only raises the value at $\emptyset$ and so only increases
slacks; hence $F'$ is supermodular and \eqref{eq:uncross} persists. Let $X$ be a set at which $F'$ minus penalties is positive; then $X\ne\emptyset$.
For $\sigma\in\Sigma$, switch the tables of $I$ by the subset with
change $\sigma$. This gives a choice of options at $H\cup X$ with
penalties at $I$ at most $|I|\rho/2$, and its original total label is
the new total label plus $a+\sigma$. At $H\cup X$, $F$ minus penalties is
positive, so that label lies outside $Z$. Hence the new total label avoids $Z-a-\sigma$ for
every $\sigma\in\Sigma$, that is, it avoids $Z'$.

By induction we can exclude at most $\beta(G,d,Z')$ further elements
outside $H$ to ensure $F(H\cup X)\le|I|\rho/2$ for all these $X$.
As in the proof of \cref{thm:positive}, return to the original family, and let $J$
consist only of the elements fixing the patterns at $I$ and those
supplied by induction. For any $\tilde X\in\cL_J$, apply this inequality to
$\tilde X\setminus H$. Since
$\tilde X\cap H$ lies in $\cL_{J_0}$ and is contained in $T$, \cref{clm:trim} gives
$F(\tilde X\cap H)\le M$, and supermodularity gives
\[
 F(\tilde X)\le F(\tilde X\cup H)+F(\tilde X\cap H)-F(H)
       \le |I|\rho/2+M-F(H)< |I|\rho/2+\rho<2|I|\rho.
\]
By \cref{clm:increase},
$|J|\le d|I|+\beta(G,d,Z')\le \beta-2|I|\nu$. Hence
\[
        b-|J|\ge 2|I|\nu-(d+1)m-h(m)=(2|I|-1)\nu+2dm\ge 4|I|dm
\]
by \eqref{eq:B}. Now inequality \eqref{eq:floor} gives a surviving set
$T_J$ with $F(T_J)\ge4|I|dm\delta=2|I|\rho$, a contradiction.
\end{proof}

\subsection*{Exact depth for groups of prime-power order}

Recall the bound $h^*(G)$ of \cref{prop:pgroups} for a group $G$ of prime-power order.

\begin{proposition}[Exact depth with tables]\label{cor:localp}
For a group $G$ of prime-power order, both the transversal bound in \cref{thm:local}
and the enumeration depth $h(m,d)$ in \cref{thm:localopt} can be
replaced by $d\cdot h^*(G)$ without assuming condition \eqref{eq:uncross}.
Both bounds are attained, even by tables satisfying condition \eqref{eq:uncross}; for the transversal bound take $Z=\{0\}$.
\end{proposition}

\begin{proof}
Let $u_1,u_2,\ldots$ be the elements of a chain. The indicator that
$X$ selects a segment of length $j$ is
$\ind_{u_j\in X}-\ind_{u_{j+1}\in X}$, where the first term is $1$
for $j=0$ and the second is $0$ beyond the end of the chain. Each such indicator is linear in the
absence indicators $z_v=\ind_{v\notin X}$ of \cref{lem:polynomial}, so a product of at most $d$ of them
tests a pattern with degree at most $d$.

For any choice of one option at every pattern of each table,
the indicator that the resulting total label lies in $Z$
has degree at most $d\cdot h^*(G)$ in the absence indicators. Indeed, in
the group algebra of \cref{prop:pgroups} write the contribution
of each table as
\[
       1+\sum_x \ind_{X\text{ has pattern }x}\,(e_{a_x}-1),
\]
where $a_x$ is the chosen label at pattern $x$. The offset
contributes the factor $e_{\lambda_0}$, and each element $v$ the factor $1+(1-z_v)(e_{\lambda_v}-1)$. Each $e_{a_x}-1$ and each $e_{\lambda_v}-1$
lies in the ideal of the proof of \cref{prop:pgroups}, in which every product of more than $h^*(G)$ of its members vanishes. So in the
expanded product every term containing more than $h^*(G)$ factors of the form $e_a-1$ vanishes. The indicator is the sum of the coefficients of $e_a$ for $a\in Z$.

Choose the default at every pattern. The label at $\emptyset$ is
$0\in Z$. At a positive set $X$ the default options have no penalty and
$F(X)>0$, so their total label lies outside $Z$. Hence the test is
one at $\emptyset$ and zero on all positive sets. Apply \cref{lem:polynomial} to the minimal
positive sets, on whose nonempty unions it also vanishes by
\cref{clm:trim}, to obtain the transversal bound.

For optimization fix optimal options at an inclusion-minimal
optimum $S$. At each table choose its optimal option whenever
its pattern is that of $S$, and its default otherwise.
Thus at every set each chosen penalty is at most its value
at $S$. Use the deletion and addition families and the functions $F^-,F^+$ of the proof of \cref{lem:isolation}. Take
$\eps>0$ so small that a deletion $Y$ with
$f(S)-f(S\setminus Y)+\eps|Y|>0$ has $f(S\setminus Y)\le f(S)$. Use the original total label minus $r$. It vanishes at
$\emptyset$. It cannot vanish at a positive set, since the chosen
options would improve the optimum or, for a deletion tie, attain it
at a proper subset of $S$.
The pattern tests still have degree at most $d$ after the chains are
restricted and reversed. By \cref{clm:trim} the nonempty unions of the minimal positive sets of each family are positive, so applying \cref{lem:polynomial} to these minimal sets gives a transversal of size at most $d\cdot h^*(G)$ for the positive sets of that family. In the final comparison of \cref{lem:isolation}, take $P$ and $Q$ to be minimum transversals of the positive deletions and of the positive additions, with the algorithm unchanged.

For exactness replace each element of the equality example of
\cref{prop:pgroups} by a disjoint block of $d$ singleton chains, and use the full power set of the new ground set.
Use one table per block, offering the label $a_i$ of the replaced
element at every pattern and the additional label $0$ at the empty pattern,
where it is the default. All penalties, the offset, and the element labels are zero. For comparable patterns the options uncross by reordering.
For incomparable patterns neither pattern is empty, so both chosen
options have label $a_i$, which is offered at both output patterns. A nonempty set meets some block and so uses that block's generator
$a_i$. For this $i$, at most $\ell^{\mu_i}-1$ blocks offer $a_i$, so the
number of uses of $a_i$ lies in $[1,\ell^{\mu_i}-1]$ and the label
cannot be zero. With
$F(X)=|X|$ and $Z=\{0\}$ all $d\cdot h^*(G)$ singletons must be met.

For the depth, minimize $-|X|$ with target zero. Only $\emptyset$ is feasible. Making
it the least minimizer on $\pin{P}{Q}$ requires all $d\cdot h^*(G)$ exclusions.
\end{proof}

\subsection*{Chains and table labels}

\begin{proposition}[Representing lattice homomorphisms by chains]\label{prop:chains}
Let $\cL\subseteq2^V$ be a ring family on a finite set $V$, and let $\zeta\colon\cL\to\Z$ satisfy
$\zeta(X\cap Y)=\min\{\zeta(X),\zeta(Y)\}$ and $\zeta(X\cup Y)=\max\{\zeta(X),\zeta(Y)\}$.
Then there is a chain on which the length of the segment selected by
any $X\in\cL$ determines $\zeta(X)$.
\end{proposition}
\begin{proof}
If $\cL$ is empty, take the empty chain. Otherwise, for any attained
value $j$ above the minimum, intersect all members passing the test $\zeta(X)\ge j$
and unite all failing members. The intersection passes and the union
fails, so monotonicity of $\zeta$ gives an element in the former but outside
the latter. Its membership is precisely the test. Taking one such
element for each successive threshold gives a chain, since the tests
are nested and distinct. Its selected segment length counts the
thresholds passed and therefore determines $\zeta(X)$.
\end{proof}

\begin{proposition}[Table labels that are not additive]\label{prop:localflow}
A table on two singleton chains with the following label sets in
$\Z/3\Z$ and all penalties zero satisfies condition \eqref{eq:uncross} for $F=0$.
\[
\begin{array}{ccccc}
     \toprule
          x=(x_1,x_2)&00&01&10&11\\ \midrule
          \Gamma_x&\{0,1\}&\{0\}&\{0,2\}&\{0,1\}\\
     \bottomrule
\end{array}
\]
Moreover, let a ring family on a finite set have two distinguished elements, whose membership gives the pattern $x$. Then no additive labels and offset make the set of values $\lambda_0+\lambda(X)$ over the members $X$ of pattern $x$ equal to $\Gamma_x$ for all four patterns.
\end{proposition}
\begin{proof}
Comparable patterns need no check, since the options uncross by
reordering. At the incomparable patterns $01$ and $10$ the possible
label sums are $0+0=0$ and $0+2=2$. The meet and join have patterns
$00$ and $11$, which offer $\{0,1\}$ each, and $0=0+0$, $2=1+1$.
All penalties are zero, so \eqref{eq:uncross} holds.

Suppose a ring family with two distinguished elements and an
additive labeling with offset realizes these label sets.
Take a set $Y$ of pattern $01$ and two sets $X^{(0)},X^{(2)}$ of pattern
$10$ with their indicated labels. The labels of $X^{(i)}\cap Y$ and $X^{(i)}\cup Y$ are
both $0$ for $i=0$ and both $1$ for $i=2$, since their labels sum to
$i$ and each lies in $\{0,1\}$.
Let $a\in\{0,1\}$ be the label of $X^{(0)}\cap X^{(2)}\cap Y$, which has pattern $00$.
The sets $X^{(0)}\cup(X^{(2)}\cap Y)$ and $X^{(2)}\cup(X^{(0)}\cap Y)$ have pattern $10$, and by
modularity their labels are $0+1-a$ and $2+0-a$. One of them is $1$, impossible at pattern $10$.
\end{proof}

\section{Model of computation and minimization over $\pin{P}{Q}$}\label{sec:implementation}

We implement the minimization oracle of \cref{sec:oracle} with a
value oracle and an explicit ring family, in the following model of computation.

A value is a bit, a natural number used as an index, an exact
rational register, a pair of values, or a finite vector of values.
The operations are addition, subtraction, multiplication, division by
a nonzero register, and comparison on rational registers; addition,
subtraction truncated at zero, multiplication, and comparison on
indices; the Boolean operations on bits; and forming pairs, selecting
either component of a pair, reading the length of a vector, and reading
an entry by index. Programs
combine operations by composition, branching, loops whose number of
iterations is a computed index, and tabulation, which builds a vector
of computed length by running one program on each index. A query takes the incidence vector
of a member of $\cL$ and returns its value in one rational register. An element of the fixed group $G$ is an index below $m$, and sums in $G$ are read from a fixed addition table.

A bit or a rational register occupies one word, an index $i$
occupies $i+1$ words, a pair occupies the words of its entries plus
one, and a vector occupies the words of its entries plus its length
plus one. An operation or a query costs the square of one plus the
number of words it reads and writes. A loop or a tabulation costs the
sum of the costs of its body runs plus the square of one plus its number of iterations.
Combining two runs costs the sum of their costs plus one. The
size of a rational in lowest terms with positive denominator is one
plus the binary lengths of the absolute value of its numerator and of
its denominator. An algorithm is strongly polynomial
if its cost is bounded by a polynomial in the number of input
entries and every register it holds has size polynomial in that
number and the largest size of an input register or oracle answer.

Only the reduction of integer input data into $G$ (as in
\cref{cor:weighted}) uses one further operation: division with
remainder of an integer $\xi$ by an integer $q>0$, returning
$\lfloor \xi/q\rfloor$ and $\xi-q\lfloor \xi/q\rfloor$, charged like the
other operations. For fixed moduli, the tuple of remainders of the coefficients $\xi_{1v},\dots,\xi_{kv}$ of an element $v$ is turned into the index of an element of $G$ by comparing it with the fixed list of residue tuples of the elements of $G$.

\paragraph{Explicit descriptions.}
On a nonempty ground set, the empty family is described by requiring and excluding the same element. Every nonempty ring family $\cL$ has an explicit description as in
\cref{sec:intro}. Let $X_0$ be its least member and $\operatorname{cl}(v)$ the
least member containing $v$, when one exists. Every member $X$ is the
union of $X_0$ and the sets $\operatorname{cl}(v)$ for $v\in X$. So we can require $X_0$,
exclude elements that never occur, and let each other element $v$ imply
$\operatorname{cl}(v)$. Conversely, a set $X$ with these properties contains $\operatorname{cl}(v)$ for
every $v\in X$, so $X=X_0\cup\bigcup_{v\in X}\operatorname{cl}(v)$ is a union of members
and lies in $\cL$.

\begin{lemma}[Minimization over $\pin{P}{Q}$]\label{lem:implementation}
Under the assumptions of \cref{thm:main}, for any sets $P,Q\subseteq V$ of required and excluded elements
one can return a minimizer of $f$ over
$\pin{P}{Q}$ and its value, or report that $\pin{P}{Q}$ is empty, in strongly polynomial
time, querying $f$ only on members of $\pin{P}{Q}$.
\end{lemma}
\begin{proof}
Close $P$ and the required elements under the
implications. If the closure meets $Q$ or an excluded element,
the family is empty. Otherwise the closure is the least member $X_0$ of $\pin{P}{Q}$, and from now on $X_0$ and $\operatorname{cl}(v)$ are taken in $\pin{P}{Q}$.
Closing $X_0\cup\{v\}$ for each $v$ gives the least members
containing individual elements, or establishes that none exists.
This takes at most $n+1$ graph searches, where $n=|V|$.

The closures supply the input to Schrijver's strongly polynomial
algorithm on ring families
\cite[Sections~3--6, especially (23)--(27)]{Schrijver}.
This algorithm queries $f$
only on members of $\pin{P}{Q}$.

Schrijver bounds the number of arithmetic operations and oracle calls. To account for register sizes as well, we show that every number stored by the algorithm has bit length polynomial in $n$ and the largest answer length. Following~\cite[Section~6]{Schrijver},
replace each member $X$ by $X\setminus X_0$, drop the elements that
lie in no member, and merge
elements with the same least member into atoms. The members then
correspond to the downsets of the partial order on the atoms in which $u$ lies below $v$ if every member containing $v$ contains $u$, and we
identify each member with its downset. For a downset $X$ of atoms we
write $f_0(X)=f(X_0\cup X)$, reading $X$ as the union of its atoms.

For an atom $u$ let $N_u$ be the largest member avoiding $u$, and put
$\tilde c(u)=\max\{0,f_0(N_u)-f_0(N_u\cup\{u\})\}$, extended additively
to sets of atoms. For a set $X$ of atoms let $\operatorname{cl}(X)$ be the least
member containing it. Schrijver \cite[(23), (26), and the end of Section~6]{Schrijver}
minimizes
\[
  \tilde f(X)=f_0(\operatorname{cl}(X))-f_0(\emptyset)+\tilde c(\operatorname{cl}(X)\setminus X)
\]
over all sets $X$ of atoms, so that $\tilde f(\emptyset)=0$. This
function is submodular \cite[(24)--(27)]{Schrijver}. If $X$ minimizes $\tilde f$, then $\operatorname{cl}(X)$ minimizes $f_0$ over the members, since $\tilde f(X)\ge f_0(\operatorname{cl}(X))-f_0(\emptyset)$ with equality on members. We return $X_0\cup\operatorname{cl}(X)$ and obtain its value with one query of $f$.

A greedy
vector lists, for each atom, the increment of $\tilde f$ when that
atom is added along a linear order of all atoms. The algorithm starts from one greedy vector of weight $1$ and maintains the current point as a convex combination $\omega=\sum_i\alpha_i\omega_i$ of greedy vectors. Thus $\omega$ and
the $\omega_i$ are indexed by atoms; we write $\omega(v)$ for the
entry of $\omega$ at atom $v$. Each value of $\tilde f$ is a
difference of two oracle answers plus at most $n$ values of $\tilde c$.
Each value of $\tilde c$ is zero or a difference of two oracle answers,
since every atom strictly below $u$ lies in $N_u$, so $N_u\cup\{u\}$ is a member.
Hence the entries of greedy vectors have polynomial bit length.

An iteration has three steps.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Choose atoms $u,v$ with $\omega(v)<0$ and a term, say
$\omega_1$, as in~\cite[Section~4]{Schrijver}. The construction in~\cite[Section~3, proof of~(12)]{Schrijver} writes $\omega_1+\gamma(\ind_{\{v\}}-\ind_{\{u\}})$, for some $\gamma\ge0$, as a convex combination of greedy vectors of modified orders. If a diagonal entry of its triangular linear system is zero, then $\gamma=0$ and one such vector suffices; otherwise the system is solved.
\item Move from $\omega$ toward
$\omega+\alpha_1\gamma(\ind_{\{v\}}-\ind_{\{u\}})$, stopping
early if coordinate $v$ reaches zero \cite[Section~4]{Schrijver}.
The new point is a convex combination of the $\omega_i$ and the new
greedy vectors. If the move stopped early, the new greedy vectors receive total weight
$-\omega(v)/\gamma$ and $\omega_1$ keeps the rest of $\alpha_1$;
otherwise $\omega_1$ is dropped. If $\gamma=0$, the point does not
move and $\omega_1$ is replaced by the new combination.
\item Remove terms one at a time along affine dependences of the
greedy vectors, each time subtracting the multiple of a dependence
that keeps all weights nonnegative and makes one of them zero.
\end{enumerate}

From the greedy vectors alone, exact Gaussian elimination finds the affine dependences and, when no diagonal entry is zero, solves the triangular system, which gives $\gamma$. The intermediate entries of the elimination are ratios of
minors; after clearing denominators, Hadamard's inequality bounds their
bit lengths polynomially. Fix the choices in step (1), the outcome of the test
in step (2), and the term removed at each step of (3). Then steps
(1) and (2) and each removal in step (3) map the current weights
linearly to the new ones. Indeed $\omega(v)=\sum_i\alpha_i\omega_i(v)$
is linear in the current weights, and each multiple in step (3) is the removed term's weight divided by its coefficient in the dependence. The
coefficients of this map have polynomial bit length independently of
the old weights. A common denominator of the weights can grow by a
factor of at most the product of the denominators of these coefficients at
each such step.

Step (3) leaves between one and $n+1$ affinely independent greedy vectors,
and step (1) adds at most $n$ greedy vectors. Hence each iteration has at most $2n$ removals. Schrijver's algorithm makes at most $n^6$ iterations \cite[Section~5]{Schrijver}. Together these bound the bit length of the common denominator
polynomially, and the numerators satisfy the same bound since
$0\le\alpha_i\le1$. The algorithm performs polynomially many
arithmetic operations and comparisons in $n$, each on numbers of polynomial
bit length. The $n+1$ graph searches above also take polynomially many
steps in $|V|+|E|$. Since indices and vector lengths are polynomial in
$|V|+|E|$, each operation reads and writes polynomially many words,
and the whole procedure has polynomial cost in the model above.
\end{proof}

\section{Monomial families that are strict sublevel sets}\label{sec:lifts}

Brakensiek, Gopi, and Guruswami
\cite[Conjecture~3.33]{BGG} conjectured that for
all $0\le\kappa\le \eta$ the intersection-closed family $\mathcal M_{\kappa,\eta}$
defined below is the strict sublevel set $\{\mathcal A:f(\mathcal A)<0\}$
of an integer-valued submodular function $f$ evaluable in polynomial time. Their $r$
and $d$ are our $\kappa$ and $\eta$. We
determine exactly when this is possible. In particular, the
conjecture fails for $\kappa=2$ and $\eta\ge5$. The same argument applies to any set of monomials that contains
three disjoint pairs and their singletons (\cref{cor:matching}).
This appendix does not depend on the rest of the paper.

For integers $0\le\kappa\le \eta$, let $\mathcal E=\{\Lambda\subseteq[\eta]:|\Lambda|\le\kappa\}$ and
\[
      \Phi(X)=\{\Lambda\in\mathcal E:\Lambda\subseteq X\},\qquad
      \mathcal M_{\kappa,\eta}=\{\Phi(X):X\subseteq[\eta]\}.
\]
In binary coordinates the map $\Phi$ evaluates all square-free
monomials of degree at most $\kappa$. For $\kappa\ge1$ membership in
$\mathcal M_{\kappa,\eta}$ thus requires each monomial to be present
precisely when all its singletons are present.

\begin{proposition}[Classification of the families $\mathcal M_{\kappa,\eta}$]\label{prop:lifts}
A submodular function $f\colon 2^{\mathcal E}\to\R$ with
$\{\mathcal A:f(\mathcal A)<0\}=\mathcal M_{\kappa,\eta}$ exists precisely in the cases
\[
          \kappa\le1,\qquad \kappa=2\text{ and }\eta\le4,\qquad \kappa=\eta=3.
\]
In each listed case, $f$ can be integer-valued and evaluable in polynomial time. The same classification and guarantee hold if the empty monomial is omitted. They also hold with the strict sublevel set $\{\mathcal A:\min_Y f'(\mathcal A,Y)<0\}$, where $f'$ is submodular jointly in $\mathcal A$ and finitely many additional bits $Y$.
\end{proposition}

\begin{lemma}[Four families of negative value]\label{clm:four}
Let $f$ be a submodular function on all families of monomials, let
$\Phi_1,\ldots,\Phi_4$ be families with $f(\Phi_i)<0$, and put
\[
\begin{aligned}
 \Phi'_1&=(\Phi_1\cap\Phi_2)\cap(\Phi_3\cup\Phi_4),&
 \Phi'_2&=(\Phi_1\cap\Phi_2)\cup(\Phi_3\cup\Phi_4),\\
 \Phi'_3&=(\Phi_3\cap\Phi_4)\cap(\Phi_1\cup\Phi_2),&
 \Phi'_4&=(\Phi_3\cap\Phi_4)\cup(\Phi_1\cup\Phi_2).
\end{aligned}
\]
Then $f(\Phi'_i)<0$ for at least one $i$.
\end{lemma}
\begin{proof}
Apply submodularity to the two initial pairs, then to the meet of each pair with the join of the other. This gives
$\sum_i f(\Phi'_i)\le\sum_i f(\Phi_i)<0$.
\end{proof}

\begin{proof}[Proof of \cref{prop:lifts}]
Let $f'$ be submodular jointly in the given monomials $\mathcal A\subseteq\mathcal E$ and the additional bits. Then
minimizing $f'$ over the additional bits preserves submodularity in
$\mathcal A$: choose minimizers in the two input fibers and apply the
inequality for $f'$. Thus we can work
with the given monomials alone.

Each row displayed below lists members $\Phi_1,\ldots,\Phi_4$ of
$\mathcal M_{\kappa,\eta}$ for which no $\Phi'_i$ lies in
$\mathcal M_{\kappa,\eta}$, contradicting \cref{clm:four}. In each row the first four entries are
the sets $X_i$ for which $\Phi_i=\Phi(X_i)$, writing $123$ for
$\{1,2,3\}$, and so on. Each of the last four entries is a monomial
missing from $\Phi'_i$ despite the presence of all its singletons.
\[
\begin{array}{ccccccccc}
   \toprule
      &X_1&X_2&X_3&X_4&\notin\Phi'_1&\notin\Phi'_2&\notin\Phi'_3&\notin\Phi'_4\\ \midrule
 \eta\ge5,\ \kappa\ge2 &123&1245&134&2345&12&15&34&35\\
 \eta\ge4,\ \kappa\ge3 &123&124 &134&234 &12&123&34&134\\
   \bottomrule
\end{array}
\]
The singletons present in $\Phi'_1,\Phi'_3$ are those of $12$ and $34$, respectively, and both $\Phi'_2$ and $\Phi'_4$ contain all the singletons used in the row. In the first
row, for instance, $15$ occurs in neither $\Phi_3$ nor $\Phi_4$, and is
absent from $\Phi_1\cap\Phi_2=\Phi(12)$.

It remains to construct $f$ for the cases in the statement. Write $z_\Lambda=\ind_{\Lambda\notin\mathcal A}$ for the
absence indicator of the monomial $\Lambda$ in $\mathcal A\subseteq\mathcal E$,
with $z_\emptyset=0$ if the empty monomial is omitted. For
$\kappa\le1$ the function $z_\emptyset-1$ works.
Otherwise let $\mathcal A_1,\mathcal A_2,\mathcal A_3$ be the sets of
selected monomials of degrees $1,2,3$, and use the function
\[
     -\theta+5|\mathcal A_1|-2|\mathcal A_2|-2|\mathcal A_3|
       +12\left(z_\emptyset+
          \sum_{\substack{\Lambda\in\mathcal E\\|\Lambda|\ge2}}
                    (1-z_\Lambda)\sum_{i\in\Lambda}z_{\{i\}}\right),
\]
with $\theta=10$ for $\kappa=2,\eta\le4$ and $\theta=9$ for $\eta=\kappa=3$.
The penalty terms are directed cut costs or modular, so the function
is submodular. For a fixed set of singletons, selecting exactly
all its subsets in $\mathcal E$ gives the values
$-10,-5,-2,-1,-2$ for $|\mathcal A_1|=0,\ldots,4$ in the first case
and $-9,-4,-1,-2$ for $|\mathcal A_1|=0,\ldots,3$ in the second
(each list stops at $|\mathcal A_1|=\eta$). Excluding
$\emptyset$ from $\mathcal A$ increases the value by $12$, while adding an
extraneous pair or triple increases it by at least $10$. Excluding
a required pair or triple increases the value by $2$ and requires
$|\mathcal A_1|\ge2$, in which case the value on $\mathcal M_{\kappa,\eta}$ is at least $-2$. Since these changes add
for a fixed set of singletons, every set outside $\mathcal M_{\kappa,\eta}$ has nonnegative value.
\end{proof}

\begin{corollary}[Three disjoint pairs]\label{cor:matching}
Let $\mathcal E'\subseteq2^{[\eta]}$ be a set of monomials that contains
three pairwise disjoint pairs and their singletons. The family of sets $\{\Lambda\in\mathcal E':\Lambda\subseteq X\}$, $X\subseteq[\eta]$,
cannot be represented as the strict sublevel set of a submodular
function, even with additional bits minimized over.
\end{corollary}
\begin{proof}
Suppose a submodular function $f$ represents the family; by the proof of \cref{prop:lifts} we may minimize over the additional bits. Let the pairs be $\{u_i,v_i\}$ for $i=1,2,3$, and let $\Phi_1,\ldots,\Phi_4$ consist of the monomials in $\mathcal E'$ contained in
\[
 \{u_1,v_1,u_2,u_3\},\quad \{u_1,v_1,v_2,v_3\},\quad
 \{u_1,u_2,v_2,u_3\},\quad \{v_1,u_2,v_2,v_3\},
\]
respectively. Each $\Phi_i$ lies in the family, so $f(\Phi_i)<0$. Meets and joins act on each monomial separately, so the families $\Phi'_1,\Phi'_2,\Phi'_3,\Phi'_4$ of \cref{clm:four} contain both singletons, but not the pair, of $\{u_1,v_1\}$, $\{u_3,v_3\}$, $\{u_2,v_2\}$, $\{u_3,v_3\}$, respectively. So each $\Phi'_i$ lies outside the family, contradicting \cref{clm:four}.
\end{proof}

\section{Formal verification}\label{sec:verification}

\Cref{tab:lean} lists, for each theorem, proposition, and corollary, the Lean~4 declaration that
states it and the file containing the statement. The declarations are in the namespace
\[
  \texttt{GroupOptimization.CongruencySubmodular},
\]
and the files are in the folder
\texttt{lean/Challenges/CongruencySubmodular/} of \url{https://github.com/JonathanBodine/group-optimization}. The file \texttt{STATEMENTS.md} in this folder gives the Lean declaration of every numbered statement of this paper, and the lemmas and claims are stated in its subfolder \texttt{Lemmas/}. All of these statements are verified in Lean.

\begin{table}[!htb]
\caption{Results and their Lean statements.}\label{tab:lean}
\medskip

\centering\small
\begin{tabular}{@{}l@{\hspace{1.5em}}l@{\hspace{1em}}l@{}}
\toprule
Result & Declaration & Statement file\\
\midrule
\multicolumn{3}{@{}l}{\emph{Theorems}}\\
\ref{thm:main} & \texttt{minimization} & \texttt{Minimization.lean}\\
\ref{thm:positive} & \texttt{positiveTransversal} & \texttt{PositiveTransversal.lean}\\
\ref{thm:local} & \texttt{transversalWithTables} & \texttt{TransversalWithTables.lean}\\
\ref{thm:localopt} & \texttt{minimizationWithTables} & \texttt{MinimizationWithTables.lean}\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Propositions}}\\
\ref{prop:pgroups} & \texttt{primePower} & \texttt{PrimePower.lean}\\
\ref{prop:heights} & \texttt{integerPotentials} & \texttt{IntegerPotentials.lean}\\
\ref{prop:six} & \texttt{wittDesign} & \texttt{WittDesign.lean}\\
\ref{prop:sixcut} & \texttt{undirectedCuts} & \texttt{UndirectedCuts.lean}\\
\ref{cor:localp} & \texttt{primeTableDepth} & \texttt{PrimeTableDepth.lean}\\
\ref{prop:chains} & \texttt{latticeHomomorphisms} & \texttt{LatticeHomomorphisms.lean}\\
\ref{prop:localflow} & \texttt{nonadditiveTable} & \texttt{NonadditiveTable.lean}\\
\ref{prop:lifts} & \texttt{monomialFamilies} & \texttt{MonomialFamilies.lean}\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Corollaries}}\\
\ref{cor:cuts} & \texttt{cuts} & \texttt{Cuts.lean}\\
\ref{cor:weighted} & \texttt{congruencesWithIntegerCoefficients} & \texttt{CongruencesWithIntegerCoefficients.lean}\\
\ref{cor:matching} & \texttt{threePairs} & \texttt{ThreePairs.lean}\\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section*{Use of AI}
The results and proofs in this paper were derived with the help of AI agents, which also assisted in drafting the manuscript.
The authors directed the work and take full responsibility for its content and all statements therein. All numbered results are formally verified
in Lean 4; see \url{https://github.com/JonathanBodine/group-optimization}.

\begingroup
\small\raggedright
\printbibliography
\endgroup
\end{document}